\pdfglyphtounicode{parenleftbig}{0028}
\pdfglyphtounicode{parenrightbig}{0029}
\pdfglyphtounicode{bracketleftbig}{005B}
\pdfglyphtounicode{bracketrightbig}{005D}
\pdfglyphtounicode{braceleftbig}{007B}
\pdfglyphtounicode{bracerightbig}{007D}
\pdfglyphtounicode{radicalbig}{221A}
\pdfglyphtounicode{parenleftBig}{0028}
\pdfglyphtounicode{parenrightBig}{0029}
\pdfglyphtounicode{bracketleftBig}{005B}
\pdfglyphtounicode{bracketrightBig}{005D}
\pdfglyphtounicode{braceleftBig}{007B}
\pdfglyphtounicode{bracerightBig}{007D}
\pdfglyphtounicode{radicalBig}{221A}
\pdfglyphtounicode{parenleftbigg}{0028}
\pdfglyphtounicode{parenrightbigg}{0029}
\pdfglyphtounicode{bracketleftbigg}{005B}
\pdfglyphtounicode{bracketrightbigg}{005D}
\pdfglyphtounicode{braceleftbigg}{007B}
\pdfglyphtounicode{bracerightbigg}{007D}
\pdfglyphtounicode{radicalbigg}{221A}
\pdfglyphtounicode{parenleftBigg}{0028}
\pdfglyphtounicode{parenrightBigg}{0029}
\pdfglyphtounicode{bracketleftBigg}{005B}
\pdfglyphtounicode{bracketrightBigg}{005D}
\pdfglyphtounicode{braceleftBigg}{007B}
\pdfglyphtounicode{bracerightBigg}{007D}
\pdfglyphtounicode{radicalBigg}{221A}
\documentclass[11pt]{article}
\usepackage[letterpaper,hmargin=1.07in,vmargin=1.04in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amsthm,amssymb,booktabs}
\usepackage{xcolor}
\definecolor{ink}{RGB}{14,64,81}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={Adaptive loop counts and persistence in a heavy-tailed age-dependent Poisson graph},
pdfauthor={Mark Gladden - Astra 6.3},bookmarksnumbered=true]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{cor}[theorem]{Corollary}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\hp}{\widehat\Pi}
\newcommand{\dd}{\,d}
\newcommand{\ind}{\mathbf 1}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\op}{o_{\PP}}
\newcommand{\Op}{O_{\PP}}
\newcommand{\Ga}{\mathcal G}
\newcommand{\CC}{\mathcal C}
\newcommand{\indep}{\perp\!\!\!\perp}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Cov}{Cov}
\DeclareMathOperator{\rk}{rank}
\DeclareMathOperator{\dist}{dist}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv\kern.15em#1}}
\allowdisplaybreaks[2]
\title{\vspace{-1.5em}\color{ink}\bfseries Adaptive loop counts and persistence in a\\heavy-tailed age-dependent Poisson graph}
\author{Mark Gladden - Astra 6.3\\[3pt]\normalsize EQP.ai research laboratory}
\date{}
\begin{document}
\maketitle
\begin{abstract}
When persistent loop counts nearly agree on two windows at thresholds selected from the data, the corresponding counts on two fresh windows can still differ substantially. We give the random set limit of these validation differences on compact convex search domains where the leading response takes both signs. For the induced flag filtration of the one-dimensional age-dependent Poisson graph with $1/2<\gamma<1$, we prove a uniform two-term law on the closed birth--death triangle. A common stable variable is followed by an independent Gaussian or stable field. For birth and death thresholds $b,d$, the spatial response to an old vertex leaves its plateau at $d/2$ with order $\lfloor d/b\rfloor$. For $2/3\le\gamma<1/\sqrt2$, subtracting an ordered pair integral exposes a further independent Gaussian field. When exponents vary on the same input within order $1/\log n$ of $2/3$, the covariance of the Gaussian limit of the clipped residuals and their limiting scaled covariance can have opposite signs. Clipped or calibrated readings from $\lceil\log n\rceil$ and $n$ independent windows of length $n$ can then yield opposite empirical signs with probability tending to one. Finally, exact unmarked edge arrivals with shared vertex identities and a density snapshot identify a fixed exponent with high probability. Below $2/3$, an exact bounded unmarked filtration leaves the realized second fluctuation unrecoverable at a fixed pair with nonzero leading response. One additional edge count at a prespecified, suitably growing threshold suffices for uniform recovery.
\end{abstract}

\section{Matching loops on fresh intervals}\label{sec:intro}
Take four disjoint intervals of equal length. Count loops born by $b$ and still present at $d$ in the first two intervals. Search for pairs $(b,d)$ at which the two counts nearly agree, over a convex compact set spanning both signs of the leading response. What discrepancy should one expect on the other two intervals at the selected pairs? A model with one common random amplitude multiplying a deterministic surface predicts agreement to leading order in both comparisons. At the finer scale the largest absolute validation discrepancy converges in distribution to an almost surely positive variable. Even the location of a match can depend on a second random field. Theorem~\ref{th:match} gives the whole limiting set of matches.

A second observation concerns the meaning of a covariance. Near the change from Gaussian to stable pair fluctuations, one can run two graph rules on each sample, removing the contribution of individual old vertices with the interval ends taken into account. For some fixed choices of the two offsets from criticality, on intervals of length $n$ the empirical covariance is positive with high probability using $\lceil\log n\rceil$ windows and negative with high probability using $n$ windows. The smaller experiment can use the first windows of the larger one. The difference comes from how the two rules act on pairs at different distances.

\subsection{Graph and normalizations}
Use a Poisson process $\Pi$ of intensity $\Lambda(dx,du)=dx\dd u$ on $\R\times(0,1]$. Smaller marks are older. All graphs on $W=[0,n]$ are induced, with ordinary distance and no exterior neighbors. At threshold $\beta$ join $(x,u),(y,v)$, $u\le v$, when
\begin{equation}\label{eq:rule}
 |x-y|\le(\beta/2)u^{-\gamma}v^{\gamma-1},\qquad 1/2<\gamma<1.
\end{equation}
Write $X_\beta$ for the flag complex, including every clique. Fix one coefficient field. For $0<L<U<\infty$ let
\[
 T=\{(b,d):L\le b\le d\le U\},\qquad
 P_W(b,d)=\rk[H_1X_b\longrightarrow H_1X_d],\qquad B_W(\beta)=P_W(\beta,\beta).
\]
Throughout one filtration all thresholds use the same vertices. A fresh induced interval uses just its own points. In most of the paper $\gamma$ is fixed. Put
\[
 \alpha=1/\gamma,\quad p=\alpha-1,\quad \nu=1+2p,\quad
 \ell=1/p,\quad a_*=\frac1{1-\gamma}=1+\ell,\quad R=u^{-\gamma}.
\]
The radial intensity per unit length is $\alpha R^{-1-\alpha}dR$ on $R\ge1$. With $\hp=\Pi-\Lambda$, set $S_n=\int_W R\dd\hp$ and $Z_n=S_n/n^\gamma$. Integrals over points in a window include their marks. A surface norm without subscript is the uniform norm. We use natural logarithms.

\subsection{The coefficients and the three scales}
Let $\theta=(b,d)$. In a background interval of length $l$, take induced links $L_b=X_b[u\le e]$ and $L_d=X_d[u\le a]$, $0\le e\le a\le1$. Write
\[
 \mathcal D=\rk[H_1(X_b,L_b)\longrightarrow H_1(X_d,L_d)]-P_{[0,l]}(\theta),
 \quad (m_\theta,h_\theta(e,a))=\lim_{l\to\infty}l^{-1}\E(P_{[0,l]}(\theta),\mathcal D).
\]
The subscripts on $L_b,L_d$ distinguish source and target even when $b=d$. The two caps specify which vertices attach to a common extra vertex at the two times. Set $A_\beta(t)=1\wedge(\beta/(2|t|))^{a_*}$, with $A_\beta(0)=1$, and define
\begin{equation}\label{eq:profile}
 f_\theta(t)=h_\theta(A_b(t),A_d(t)),\quad
 C_\theta=\int_\R f_\theta(t)\dd t,\qquad
 D_\theta=\frac{\alpha}{p(1-p)}\int_\R |t|^p f_\theta(t)\dd t .
\end{equation}
Here $C$ is the integrated response and $D$ is the coefficient of the mean correction from the two ends. We often suppress $\theta$. For $z=(x,u)$ and $z'=(x',v)$ with $v<u$, write $r=v^{-\gamma}=Rw$ and $x'=x+Rz_0$. The clipped weights and the full-line pair shape are
\begin{align}
 G_W(z)&=\int_W f((y-x)/R)\dd y,\nonumber\\
 K_W(z,z')&=-\int_W f\big(\max\{|y-x|/R,|y-x'|/r\}\big)\dd y,\label{eq:weights}\\
 J(w,z_0)&=-\int_\R f\big(\max\{|t|,|t-z_0|/w\}\big)\dd t,\qquad
 dM=\alpha^2w^{-1-\alpha}dw\dd z_0,\quad w>1.\nonumber
\end{align}
Clipping here means restricting the spatial integral to $W$. The corresponding one-point weight need not be the exact first projection. Put
\begin{align}
 U_W&=P_W-\E P_W-\int_W G_W\dd\hp,\qquad
 Q_W=\int_{W^2,\ v<u} K_W(z,z')\dd\hp(z')\dd\hp(z),\label{eq:UV}\\
 V_W&=\begin{cases}U_W,&p>1/2,\\ U_W-Q_W,&p\le1/2.\end{cases}\nonumber
\end{align}
The strict order counts an unordered pair once. Both single compensations and the constant term are included. For $p>\sqrt2-1$ we use the covariance
\begin{equation}\label{eq:Sigma}
 \Sigma(\theta,\theta')=\lim_{l\to\infty}\frac1l
 \E[V_{[0,l]}(\theta)V_{[0,l]}(\theta')] .
\end{equation}

\begin{theorem}[Uniform rank law]\label{th:main}
The densities exist, with errors $O(l^{-p})$ per unit length uniformly in $\theta,e,a$ for $l\ge1$. The functions $m,C,D$ are continuous and $m>0$. We have
\begin{equation}\label{eq:two}
 (Z_n,Y_n)\ \Rightarrow\ (Z_\alpha,Y),\qquad
 Y_n=\frac{P_W-nm-CS_n}{s_n},\qquad Z_\alpha\indep Y .
\end{equation}
Here $\log\E e^{itZ_\alpha}=\int_0^\infty(e^{itx}-1-itx)\alpha x^{-1-\alpha}\dd x$.
The field $Y$ is centered, continuous and nondegenerate at every pair.
\begin{center}
\normalfont\renewcommand{\arraystretch}{1.16}\begin{tabular}{@{}lll@{}}
\toprule
Range&$s_n$&Law of $Y$\\
\midrule
$p>1/2$&$\sqrt n$&Gaussian with covariance $\Sigma$\\
$p=1/2$&$\sqrt{n\log n}$&Gaussian with covariance $\frac12\int J\otimes J\dd M$\\
$p<1/2$&$n^{1/\nu}$&strictly $\nu$-stable with exponent \eqref{eq:nu}\\
\bottomrule
\end{tabular}
\end{center}
For a real finite evaluation contrast $v$, writing $vJ=\sum_i v_iJ_{\theta_i}$, the last exponent is
\begin{equation}\label{eq:nu}
 \log \E e^{i vY}=\int dM\int_0^\infty
 (e^{i\rho vJ}-1-i\rho vJ)\rho^{-1-\nu}\dd\rho .
\end{equation}
In the last two rows $Q_W/s_n-Y_n\to0$ uniformly in probability. In both rows $vY=0$ almost surely exactly when $vf$ vanishes identically. Distinct labels $(d,\lfloor d/b\rfloor)$ suffice for full dimension.

For $\sqrt2-1<p\le1/2$, equivalently $2/3\le\gamma<1/\sqrt2$, one has the stronger limit
\begin{equation}\label{eq:three}
 \left(Z_n,\frac{Q_W}{s_n},\frac{P_W-nm-CS_n-Q_W}{\sqrt n}\right)
 \Rightarrow (Z_\alpha,Y,\Ga_\Sigma)
\end{equation}
with independent entries and $\Ga_\Sigma$ centered continuous Gaussian. For every $p>\sqrt2-1$ the limit \eqref{eq:Sigma} exists uniformly with polynomial error along dyadic lengths and is positive definite on every finite list of distinct pairs.
Finally,
\begin{equation}\label{eq:mean}
 \norm{\E P_W-nm+D n^{1-p}}=O(n^{(1-p)/(2-\gamma)})=o(s_n).
\end{equation}
All functional convergences use continuous measurable interpolants whose sup distance to the indicated normalized fields tends to zero in probability.
\end{theorem}

With expectation centering the numerator in \eqref{eq:two} should thus be $P_W-\E P_W-CS_n-D n^{1-p}$. The same substitution works in \eqref{eq:three}, retaining the subtraction of $Q_W$. At criticality the drift changes the third-scale limit by $D$ if omitted. At a zero of $C$ the first random term vanishes at that pair. If in addition $p<1/2$ and $D\ne0$, then $(P_W-\E P_W)/n^{1-p}\to D$ in probability, since $(1-p)\nu>1$. In particular, for $C=0$, $p<1/2$ and $D>0$ we have $\PP(P_W>\E P_W)\to1$. For nonzero $C$ the first random term is larger than this drift.

The interquartile width is asymptotic to $n^\gamma |C|$ times the width of $Z_\alpha$ off the zero set and to $s_n$ times that of $Y_\theta$ on it. Indeed each scalar limit has characteristic function of modulus $\exp(-c|t|^q)$ for some $q>1,c>0$, giving an analytic density by Fourier inversion and strictly increasing distribution function. At a zero no affine normalization gives a nondegenerate $\alpha$-stable law. Two continuity quantiles would force a scale comparable to $s_n$ and a bounded shift in those units, hence a subsequential affine image of the second law, whose index differs from $\alpha$.

\subsection{Relation to previous work and proof plan}
Hirsch and Juh\'asz \cite[Theorem 2]{HJ} prove a variance-normalized Betti central limit theorem in induced intervals for $0<\gamma<1/4$. Hirsch and Owada \cite[Theorem 3.5]{HO} prove a $1/\gamma$-stable limit for clique counts when $1/2<\gamma<1$. The reach coefficient in their equation (2.1) is $\beta/2$ in our units, and their score sum in equation (3.1) restricts the oldest vertex to the observation window while counting its cliques in the full process. For persistent homology, compare the simplex estimates of \cite[Lemmas 2.10--2.11]{HST} and the functional central limit theorem of Krebs and Hirsch \cite[Theorem 2]{KH} in the Skorokhod topology for cylindrical \v Cech and Vietoris--Rips filtrations. Here a bounded threshold allows unbounded edge lengths, and a single inserted point can remove the entire rank.

The fixed finite lists of diagonal queries, including cancellation and the second law, are covered by \cite[Theorems 1.1 and 1.2]{G}. The last paragraph of \cite[Section 7.5]{G} gives a third Gaussian variable at criticality. We use the cone comparison, conditional insertion and ordered overlap ideas of \cite[Sections 2--6]{G}. The two-time source condition and the uniform estimates below allow a query chosen from the data. The key approximation is made after exposing all older marks. With no nearby older point the predictable increment is close to $G_W$. With one such point there is a second contribution, $K_W$. Measuring proximity in units of the \emph{older} radius makes the remaining error integrable beyond second order throughout the range of \eqref{eq:three}. Spatial splits then control the discrepancy between the full corrected process and a sum of independent blocks.

Section~\ref{sec:geometry} derives the rank response, its order of contact and signs. Sections~\ref{sec:pred}--\ref{sec:block} control conditional insertions, the interval ends, ordered pairs and the remaining spatial fluctuations. The block argument also prepares a common bound in a neighborhood of the critical exponent. Section~\ref{sec:select} treats diagrams and matching. Sections~\ref{sec:move}--\ref{sec:emp} vary the exponent on common marks and analyze the sampling experiment. Section~\ref{sec:obs} asks what an unmarked observer can recover on the original realization. Appendices~\ref{app:degrees} and~\ref{app:extreme} give a degree-based implementation of the covariance experiment and the law of its largest signed deviations over sample sizes.

\section{What the two thresholds detect}\label{sec:geometry}
\subsection{The source condition}
Work in the chain space at death and abbreviate
\[
 Z=Z_1(X_b),\quad B=\partial C_2(X_d),\quad E=C_1(L_d),\quad
 W_b^*=\{c\in C_1(X_b):\partial c\in C_0(L_b)\}.
\]
For any nested subcomplexes $L_b,L_d$ the change in rank on attaching their cones with the same apex is
\begin{equation}\label{eq:rel}
 \mathcal D=\dim\frac{W_b^*+B+E}{B+E}-\dim\frac{Z+B}{B}.
\end{equation}
Indeed the cone is connected and acyclic, even for empty link if we keep its apex. Its inclusion induces an injection on $H_0$, so the absolute-to-relative map is an isomorphism on $H_1$ by the exact sequence, naturally at the two times. The quotient chains identify with the background modulo the link. Lifting relative source cycles gives precisely $W_b^*$ and lifting late boundaries gives $B+E$. The relative rank is therefore $\dim W_b^*-\dim(W_b^*\cap(B+E))$. An early edge with empty early link and included in the late link lies in $C_1(X_b)\cap(B+E)$ but fails the source boundary condition. To see the effect on the rank itself, take a background consisting of one early edge with both links empty. The correct rank is zero. Replacing $W_b^*$ by all early edge chains would give rank one, since $B+E=0$.

Inserting the intermediate space $Z+B+E$ exhibits a gain and a loss,
\[
 \mathrm{gain}=\dim\frac{W_b^*+B+E}{Z+B+E},\qquad
 \mathrm{loss}=\dim\frac{(Z+B)\cap(E+B)}{B}.
\]
The gain is at most the number of birth-link components, since the boundary gives an injection of $W_b^*/(Z+C_1(L_b))$ into $H_0 L_b$. It is at least the rank of the boundary image of $W_b^*$ in $H_0 L_d$, since that map factors through the gain quotient. The loss is at most the rank of $H_1 L_d\to H_1 X_d$, as an edge chain of the link which is a cycle in the background is a link cycle.

For two apices adjacent already at birth use the \emph{simplicial union} of the two background links at each time. In a flag complex the two closed stars and their intersection are contractible, the latter being the closed star of the apex edge. Their union is connected and acyclic, so the same argument applies. Inducing a complex on the union of link vertices could insert an edge between separate singleton links. With just this background edge and the two apices the actual complex is a square, and inducing the union would erase its loop.

\subsection{Cuts, regularity and freezing}\label{sec:cuts}
For ordinary ranks the second quotient in \eqref{eq:rel} gives a cost of at most one per changed birth edge or death triangle by comparison of subspaces. Equivalently, for inclusions of pairs of complexes the commutative square bounds the discrepancy by the cokernel dimension at the source plus the kernel dimension at the target. Compare incomparable pairs through intersections. Gluing two complexes along subcomplexes on at most $j$ vertices at each time costs $O((1+j)^2)$ relative to adding ranks. Indeed the map from the direct sum on $H_1$ to $H_1$ of the union has kernel and cokernel bounded by $H_1$ and $H_0$ dimensions of the intersection by Mayer--Vietoris. Gluing just along a common apex or common edge gives exact addition.

We use Poisson insertion throughout. The expectation of a sum over distinct ordered points equals the integral of the expectation with those points inserted, against product intensity. On finite sets this follows by conditioning on the Poisson count and canceling the falling factorial against its factorial denominator. Exhaustion gives the nonnegative version on the line.
The older degree of a point of any mark $t$ on the line at threshold $U$ is Poisson of mean
$\int_0^t U s^{-\gamma}t^{\gamma-1}\dd s=U/(1-\gamma)$.
Charge a clique through dimension two to its youngest vertex. The $j$th moment of the total charge on a deterministic region of volume $v_0$ is $O_j(v_0+v_0^j)$ for every positive integer $j$. Expand by distinct charged vertices, insert them, and use H\"older, since each adds at most one to any other older degree. With specified vertices charge to the youngest random vertex and allow polynomial factors in the specified count. For a point insertion the changed faces use only neighbors, whose region has volume $O(\min(n,R))$ by \eqref{eq:rule}. Thus the $L^j$ norm of the supremum of the rank increment is $O_j(\min(n,R))$ for $n\ge1$.

A crossing clique has a crossing edge from its youngest vertex, with bounded expected completion cost. For a cut at the end of an interval of length $l\ge1$, the expected cost is bounded by a constant times
\begin{equation}\label{eq:cut}
 \int_0^1\int_0^t A\min(l,A)\dd s\dd t\lesssim l^{1-p},
 \qquad A=(U/2)s^{-\gamma}t^{\gamma-1}.
\end{equation}
Indeed $s=tv$, $q=(U/2)v^{-\gamma}$ leave, after the $t$ integration, $ql$ for $q\ge l$ and $q^2(1+\log(l/q))$ otherwise, against a constant times $q^{-1-\alpha}dq$ on $q\ge U/2$. With both marks above $u$, even a half-line cut costs at most
\[
 c\int_u^1 s^{-2\gamma}\int_s^1 t^{2\gamma-2}\dd t\dd s\lesssim R^{1-p}.
\]
All such bounds hold locally uniformly in $\gamma$ in the open range. Generic positive constants $c,C$ in estimates may depend on compact parameter ranges and moment orders. We use $C_\theta$ or the surface $C$ for the signed response when it occurs as a coefficient.

Cutting the background and the cone faces on crossing bases costs this same order. Tile a long interval with length-$l$ pieces and one remainder of expected cost $O(l+1)$. Each upper and lower limiting mean density is within $O(l^{-p})$ of the length-$l$ quotient. Sending $l$ to infinity proves existence and the first estimate of Theorem~\ref{th:main}.

For constant caps, moving a cap costs $O(l|\Delta a|)$ in expected faces by charging to the youngest vertex in a changed base simplex. The densities are Lipschitz also in the thresholds and $\gamma$. Vary one parameter monotonically, using the mark ratio in \eqref{eq:rule} for monotonicity in $\gamma$. New edges per length cost at most the difference of the full-line older means. At the entrance of an edge with marks $s<t$, any common neighbor of mark $v>t$ satisfies
\[
 s^{-\gamma}t^{\gamma-1}\le(s^{-\gamma}+t^{-\gamma})v^{\gamma-1},\qquad
 v\le 2^{a_*}t .
\]
The width from the endpoint of mark $t$ integrated over this strip is bounded, and older common neighbors cost at most its older mean. The entrance parameter is determined by the two endpoints, so two-point insertion bounds the triangles charged at a last edge. Each fixed cone adds at most one triangle per such edge. In particular, uniformly in the caps,
\begin{equation}\label{eq:hold}
 |h_\theta(e,a)|\lesssim a,\qquad |f_\theta(t)|\lesssim(1+|t|)^{-a_*},\qquad
 |\Delta f(t)|\lesssim \Delta^\sigma(1+|t|)^{-a_0(1-\sigma)} .
\end{equation}
Here $\Delta$ is parameter distance including $\gamma$ if varied, $a_0$ is the smallest $a_*$ on the compact range and $0<\sigma<1$. The last bound interpolates decay and Lipschitz continuity, since the cap has bounded derivatives off its kink in $\beta,\gamma,\log |t|$. We can always keep $a_0(1-\sigma)>2$. This proves continuity of \eqref{eq:profile}.

On a piece of length at most $cM_0$, $M_0\ge1$, take deterministic spatially varying caps with sum of variations $V_a$. Comparing the mean change to the integrated constant-cap density costs
\begin{equation}\label{eq:freeze}
 O(M_0 l^{-p}+l V_a),\qquad 1\le l\le M_0.
\end{equation}
Cut into blocks of length $l$, freeze at a common site per block and bound changes by the strips between the extreme caps there. Apply the tile estimate on every block, with $O(1+l^{1-p})$ on a short remainder. For two adjacent apices freeze both sets of caps before simplifying their union. The closer scaled center then gives the larger cap at both times. Thus the change on adding the first given the second, at scaled distances $t_1,t_2\ge0$, has frozen density
\[
 f(\min(t_1,t_2))-f(t_2)=f(t_1)-f(\max(t_1,t_2)).
\]
This explains the sign and the maximum in \eqref{eq:weights}.

\subsection{Realizable bars and a strict discrepancy}\label{sec:bar}
A finite pattern specified by strict inequalities with marks bounded away from zero can be isolated at any fixed finite threshold with a positive expected number of copies per unit length. Require one point in each of small disjoint boxes and no further point able to touch a possible occupant. The excluded area is finite, since at mark $s$ its width is $O(1+s^{-\gamma})$. Translate into disjoint tiles and use linearity of expectation.

\begin{lemma}\label{lem:bar}
Inside any open box meeting $0<x<y<\infty$ there is an isolated pattern with just one bar of positive length in degree one, born and dying in the box. Its endpoints have joint density bounded below on a smaller rectangle under independent uniform placement in the pattern boxes.
\end{lemma}
\begin{proof}
Choose interior times $B_0<D_0$. Temporarily use young marks $t_0\in(0,1)$ and two old marks $s\ll t_0$ at $\pm A$ where $A=(D_0/2)s^{-\gamma}t_0^{\gamma-1}$. The old edge enters at $4As=o(1)$. Put a young point at zero, leave the gap immediately to its right of length $B_0/(2t_0)$, and fill out to near the two old points by young chains with strictly smaller steps. Keep all young points strictly between the old ones, with end attachments before $B_0$. At $B_0$ the old neighborhoods stop far short of the central gap for small $s$.

Omit the old edge first. Young components have zero first homology by removing the leftmost vertex with clique link. Each old vertex sees a prefix or suffix, connected in each young component it meets. Before $B_0$ the two stars meet opposite sides of the gap and cannot join across it. Afterwards the young graph is connected. Hence these attachments without the old edge give zero first homology, by the cone formula. Adding the old edge makes one loop precisely when its ends already have a path and no common neighbor. The first common neighbor is the central point at $D_0$. Its triangle kills the loop, and the same cycle through the gap represents it throughout the intervening times.

Small perturbations preserve the order of entrance times for properly nested young spatial intervals, the unique largest consecutive gap, the prefix and suffix orders and the strict margin for the first common neighbor over all competitors. Break the tie of the two central attachments slightly. Conditional on the other coordinates, moving the point just right of the gap and the farther old point now varies the two times separately with nonzero affine slopes. Shrink the other boxes to leave a common open rectangle in their image. This gives the density assertion.
\end{proof}
For any fixed observation horizon we impose isolation through the larger of that horizon and the prescribed death. Taking $B_0<b\le d<D_0$ proves $m_\theta>0$.

Consider the surrogate that keeps the exact loss in \eqref{eq:rel} and counts only the gain visible in $H_0L_d$. Denote its profile and response by $f^{(0)},C^{(0)}$. These densities exist by the cut argument. For the boundary image, use differences of eligible endpoints in common birth components modulo death-link edges, changing dimension by at most one per edge. For loss compare the ranks from $Z$ modulo $B$ and modulo $B+E$. The bounds by link components and cycles give the same integrable tails.

\begin{prop}\label{prop:bias}
For every $b<d$, $C^{(0)}<C$. In fact $f^{(0)}(t)<f(t)$ at every finite $t>d/2$.
\end{prop}
\begin{proof}
The boundary map gives the weak inequality in every component. Choose $b<\beta_*<d$ and place two endpoints of mark $s<A_b(t)$ at separation $\beta_* /(2s)$. Join them by a chain of mark $v\in(A_d(t),1)$ with steps shorter than $b/2$. For small $s$ the separation exceeds twice the death reach $(d/2)s^{-\gamma}v^{\gamma-1}$. At birth the old edge is missing and the complex has zero first homology by the prefix and suffix argument. At death this edge enters without any triangle on it. Only the endpoints belong to the links. The birth path closes with the old edge into a nonboundary at death by its old-edge coefficient. Its image modulo the link survives since the link has zero first homology. Yet the boundary image in $H_0L_d$ vanishes. Strict isolated copies contribute one extra dimension each, also over a neighborhood of the prescribed $t$. Outside the plateau this gives strict inequality in density. Integrating gives $C^{(0)}<C$.
\end{proof}

For example, take $\gamma=2/3$, $(b,d)=(2,11/5)$ and $t=3/2$. Use positions $0,19/5,23/5,42/5$ and marks $1/8,(49/50)^3,(49/50)^3,1/8$. Only the outer vertices satisfy either cap. Their mutual reach grows from $8$ to $44/5$, and the mixed reaches $200/49$ and $220/49$ lie strictly between $19/5$ and $23/5$. The inner vertices meet at birth. Thus the birth graph is a path and the death graph a chordless square. The birth path contributes one to the gain, with zero image in $H_0L_d$. All these tests are strict.

\subsection{Order of contact and rank of the pair field}
\begin{prop}\label{prop:contact}
Put $\lambda=d/2$, $k=\lfloor d/b\rfloor$ and $\kappa=(b/d)^{a_*}$. Then $f(t)=-m$ on $|t|\le\lambda$, $f(t)>-m$ at every finite $t>\lambda$, and
\begin{equation}\label{eq:power}
 f(t)+m\asymp (t-\lambda)^k\qquad(t\downarrow\lambda).
\end{equation}
The comparison is uniform in a sufficiently small neighborhood of any diagonal pair.
\end{prop}
\begin{proof}
On the plateau the whole target is coned. Beyond it put $a=A_d(t)$, so $A_b(t)=\kappa a$ and $1-a\asymp t-\lambda$ near the endpoint. Call marks above $a$ young in this proof. Decompose chains of $W_b^*$ into cycles and paths with eligible ends by a spanning forest. Split them at every old vertex. A segment with $j<k$ young internal vertices vanishes modulo $B+E$ for $a$ near one. Indeed for $j\ge1$ fan from the older end $s$ toward the other end $s'\ge s$. Each step costs at most $(b/2)s^{-\gamma}a^{\gamma-1}$. The closing edge exists at death even when $j+1=d/b$, since $s'\le a$, and belongs to $E$. The internal diagonals require at most $j\le k-1<d/b$ steps, so the strict slack absorbs $a^{\gamma-1}$ near one. A return to the same point uses the fan without a closing edge. An all-young simple cycle with fewer than $k$ vertices fills by the same bound with steps at most $b/(2a)$. An old edge alone belongs to $E$. This splitting only computes the class modulo $B+E$ after starting with a valid source chain.

The surviving dimension is therefore bounded by the number of birth edges touching a young vertex in a young component with at least $k$ vertices. Each such vertex lies in a connected set of $k$ young vertices within bounded distance for $a>1/2$. Under insertion the $k$ marks cost $(1-a)^k$, the $k-1$ relative positions cost a bounded factor and the incident degree has bounded mean at marks above $1/2$. This gives the upper bound.

For the lower bound take two marks in fixed small intervals just below one with gap strictly between $d/2$ and $(k+1)b/2$, still exceeding their death reach. Put $k$ points of marks in $(a,1]$ across it with every step shorter than $b/2$. Extend outwards on both sides with chains of marks just below one, ending at marks strictly below $\kappa a$. Make the extensions long before lowering the marks, so neither terminal vertex can meet the opposite side even at death. The birth path has nonzero boundary in $H_0 L_d$ because no old edge spans the gap. Isolated copies cost a constant times $(1-a)^k$ per length. For any other fixed $a>0$ below one, use marks just below and above $a$ and distances scaled by $1/a$. The strict margins give uniform bounds near diagonal pairs where $k=1$.
\end{proof}

Write $H(t)=\int_t^\infty f(s)\dd s$ for $t\ge0$, $g(t)=H(t)+tf(t)$ and $z=|z_0|$. The intersection of the sublevel intervals defining the maximum in \eqref{eq:weights} has length $((w+1)t-z)_+-((w-1)t-z)_+$. Integrating against the derivative of this length yields
\begin{align}
 -J(w,z)&=(w+1)H(z/(w+1))-(w-1)H(z/(w-1))\nonumber\\
 &=\int_{w-1}^{w+1}g(z/y)\dd y,\qquad \partial_z J(1,z)=f(z/2)\quad(z>0).
 \label{eq:lens}
\end{align}
The extension to $w=1$ is continuous. For $w>1$, $J=-C$ through $z_*=(w-1)d/2$. Immediately beyond,
\begin{equation}\label{eq:departure}
 -J(w,z)-C=(w-1)\int_\lambda^{z/(w-1)}(f(t)+m)\dd t
 \asymp(z-z_*)^{k+1}.
\end{equation}
Thus even at the same death $3$, births $2$ and $1.2$ give different contact orders, two and three for the pair shape.

The critical quadratic form is proportional to $\int(vJ)^2\dd M$. In the stable case the real part of \eqref{eq:nu} is $-c_\nu\int |vJ|^\nu\dd M$, where $c_\nu=\int_0^\infty(1-\cos r)r^{-1-\nu}\dd r\in(0,\infty)$. Either expression vanishes just when $vJ=0$ almost everywhere, hence everywhere by continuity and full support on $w>1$. At $w=1$ differentiation gives $vf=0$, and the converse follows from the integral. For distinct labels first subtract the common plateau identity. At the smallest active death the coefficient of the smallest active power in \eqref{eq:power} must vanish, since all higher active powers are little-oh of it. Repeat through the powers and deaths. This proves the asserted sufficient rank test. Compactness of the unit sphere and Fourier inversion give smooth densities for the resulting full-dimensional laws. These orders in spatial distance give no multiplicity statement for a threshold zero of $C$.

At every zero of $C$, \eqref{eq:departure} gives a negative direction. More generally positive (respectively negative) stable jumps occur exactly if $g$ is somewhere negative (respectively positive). One direction follows by integration and the other by taking $w\to\infty$, $z=wt$ in \eqref{eq:lens}, then using continuity on a patch of positive $M$-measure. Also
\begin{equation}\label{eq:drift}
 D=\frac{2\alpha}{1-p}\int_0^\infty t^{p-1} H(t)\dd t
\end{equation}
by Fubini.

\subsection{Where cancellation occurs}
\begin{prop}\label{prop:zeros}
On each ray $d=rb$ with $1\le r<1+(1-\gamma)/2$, $C$ is positive for sufficiently small $b$ and negative for sufficiently large $b$, uniformly on compact subranges of these ratios. The zero set on each such ray is nonempty and compact in the positive half-line. For some $\eta(\gamma)>0$, at every zero with $1\le r\le1+\eta(\gamma)$ one has $D>0$ and $J\le0$, with strict inequality precisely for $|z_0|>(w-1)d/2$.
\end{prop}
\begin{proof}
Rescaling $(x,u)\mapsto(ax,u/a)$ preserves intensity and the edge rule. The loss density at death cap $a$ is at most $a m_{d,d}$. We first check $m_{d,d}=o(d^2)$. Reveal points in age order. A gain needs two older neighbors and the expected charge from three or more is $O(d^3)$ per length by the full-line Poisson degree. Given exactly two on the line, they must be nonadjacent and connected previously for a gain. In particular a further edge must leave the pair. Given these neighbors, the remaining older process is restricted outside the neighbor region. For their marks $v_1,v_2$ the chance is at most $1\wedge c d(v_1^{-\gamma}+v_2^{-\gamma})$ by the integrated full degrees. The conditional mark law at fixed insertion mark is independent of $d$ by spatial scaling. Dominated convergence, also over the insertion mark, proves the claim. Restricting to a window preserves the necessary condition.

In units $b/2$ use a middle point near mark one and two endpoints slightly below $\kappa a$, where $a<1$ is close to one and the middle mark exceeds $a$. Both endpoints can meet the middle at birth and be separate at death in the link. The limiting strict inequality is $2\kappa^{-\gamma}>r/\kappa$, equivalent to $r^2<2$. Small boxes work over an interval of caps of positive length. The two relative positions cost $b^2$ per unit length and isolation has probability bounded below. The gain in \eqref{eq:profile} thus contributes at least a constant times $b^3$, whereas $\int A_d=d/\gamma$ makes the loss $o(b^3)$.

For large $b$, a birth-link component has an oldest vertex with no older neighbor in that link. Taking the long-window limit by insertion gives a gain bound $A_b(t)e^{-b/(1-\gamma)}$ in density. We claim that for every $\epsilon>0$ and $b\ge1$,
\begin{equation}\label{eq:dense}
 m_{b,d}\ge c_\epsilon b^{-1}
   \exp\{-b[r/(1-\gamma)-1/2+\epsilon]\}.
\end{equation}
In units $b/2$ prescribe an edge at $0,g_0$ with $g_0<1$ near one and marks near one. Continue on both sides at first by steps $h_0<1$ such that $g_0+h_0>r$, then by steps below one to two distant old vertices of equal small mark $s$ at distances about $c_1s^{-\gamma}$ from the center, $c_1>2r$. They are adjacent at birth for small $s$ since $s^{-1}\gg s^{-\gamma}$. All other young points may have marks near one. None of these additional vertices is a common neighbor of the designated edge at death. At limiting gap and marks one, the area for possible common neighbors in these units is $\int_0^1(2rv^{-\gamma}-1)\dd v=2r/(1-\gamma)-1$. Dominated convergence allows small strict boxes for which the exclusion area for other common neighbors, together with the boxes, costs at most the exponent in \eqref{eq:dense} after scaling. Require one point in each box and exclude just those other common neighbors. Positive powers of $b$ in the probability can be dropped for $b\ge1$. Each successful tile of length $O(b)$ supplies a cycle with its own designated edge, whose coefficient vanishes on every death boundary. These cycles are independent in the image even with edges between tiles. This proves \eqref{eq:dense}. Now the loss on the plateau of length $d$ dominates the integrated gain since $r/(1-\gamma)-1/2<1/(1-\gamma)$. Strict choices and finite covers give both uniform assertions.

For the signs at zeros start on the diagonal. By \cite[Lemma 2.1]{G}, $h_{d,d}(a,a)/a$ increases strictly with $1/a$. Indeed in rescaled coordinates the source runs to mark one, and the ambient horizon increases to $1/a$. The degree-zero kernel increases and the degree-one image decreases. An isolated path through any new time strip between previously separate source points gives strictness. Thus $f/A_d$ increases strictly past the plateau. At a zero a positive tail is necessary, $H(t)>0$ for $t>0$, and $D>0$ by \eqref{eq:drift}. While $f$ is negative beyond the plateau it increases, giving $g(t)=\int_0^t(f(t)-f(s))\dd s>0$. The nonnegative part also gives $g>0$.

For nearby pairs rescale by the death cap. The link caps are now $\kappa,1$. For all horizons $1/a\ge T_0>1$ a lower bound on $f/a$ is the density of the boundary image in $H_0L_d$ of birth paths through $T_0$ with ends through mark $\kappa$, minus the image density from $H_1L_d$ into the death graph through $T_0$. The paths remain available and the latter upper bound on loss can only decrease. At fixed $T_0$ both densities are continuous by the cut and entrance estimates, since changing one eligible endpoint in a fixed component costs at most one dimension. On the diagonal this bound equals the normalized response at $1/T_0$. Choose $T_0$ giving a positive value there. This supplies a uniform positive tail near each diagonal zero.

Just past $\lambda$, at a nearby zero, $g(t)=t(f(t)+m)-\int_\lambda^t(f(s)+m)\dd s>0$ by the uniform linear bounds of Proposition~\ref{prop:contact}. On the intervening compact range use continuity and diagonal strictness. Also $D$ stays positive. The uniform ray bounds imply that zeros with ratios tending to one accumulate only at diagonal zeros in a compact positive range. This gives a common $\eta$ and the assertion for $J$ by \eqref{eq:lens}.
\end{proof}

\section{Approximating the conditional change}\label{sec:pred}
Reveal points by increasing mark. Given the past $\xi$ in $W$ before $u$, write $F_W(z,\xi)$ for the expected change in $P_W$ from inserting $z=(x,u)$, averaging an independent younger process. Write
\[
 J_W(z)=\int_{W,\ v<u}K_W(z,z')\dd\hp(z').
\]
At every evaluation the predictable identity is
\begin{equation}\label{eq:mart}
 P_W-\E P_W=\int_W F_W\dd\hp .
\end{equation}
This is the finite-window case of \cite[Theorem 1.1 and equations (1.7)--(1.9)]{LP}. Mark slices have zero intensity and $P_W$ is square integrable by the count bound. Directly, expand the conditional expectation over the remaining Poisson count. At an arrival it jumps by $F_W$. Differentiating between arrivals gives $-\int_W F_W((x,u),\xi)\dd x$ by removing a lower-limit variable and differentiating the Poisson exponential. Polynomial count bounds justify the integrated derivative term by term. The isometry follows by conditioning for simple predictable integrands and $L^2$ approximation.

\begin{lemma}[Uniform conditional errors]\label{lem:pred}
Put $\delta=p/5$, $\delta_0=p/(1+2p)$. Uniformly in the interval and insertion, for $q>1$,
\begin{align}
 \norm{F_W(z,\varnothing)-G_W(z)}&\lesssim R^\gamma,\label{eq:empty}\\
 \E\norm{F_W-G_W}^q&\lesssim_q R^{q\gamma}+R^{q-p}+R^{q(1-p)}\log^q(2R),\label{eq:one}\\
 \E\norm{F_W-G_W-J_W}^q
 &\lesssim_q R^{q\gamma}+R^{q-p-\delta(\ell q-1)}
   +R^{q(1-\delta_0)+\delta-p}\nonumber\\
 &\hspace{10mm}{}+R^{q+2\delta-2p}+R^{q(1-p)}\log^q(2R).
 \label{eq:err}
\end{align}
The supremum is inside the moments. For the diagonal $\beta\in[L,U]$, there is also a fixed closed neighborhood of $2/3$ in $\gamma$ on which the integral over $u$ of the expected supremum of $|F_W-G_W-J_W|^q$ over both parameters is bounded uniformly in $W,x$ for some $q>2$.
\end{lemma}

\begin{proof}
We refine the shell comparison of \cite[Proposition 3.1]{G}. For a younger neighbor the cap $A_\beta((y-x)/R)$ is exact. For $v<u$ the actual radius exceeds the continuation of that younger rule by the factor $(u/v)^{2\gamma-1}$. With $\lambda_+=U/2$, $\lambda_-=L/2$ take
\[
 I=W\cap[x-\lambda_+R^\alpha,x+\lambda_+R^\alpha],\qquad
 \mathcal O=\{(x',v)\in W\times(0,u): |x'-x|\le\lambda_+(R^\alpha+rR^p)\}.
\]
All younger neighbors are in $I$. Any older point meeting $z$ or a younger point there lies in $\mathcal O$. The count $N_0$ in $\mathcal O$ has bounded moments since $R^\alpha u=1$ and $R^p\int_0^u v^{-\gamma}\dd v=1/(1-\gamma)$.

Cut the younger process in $I$ into the core within $\lambda_+R$ and the two sides of shells between $\lambda_+ RT$ and $2\lambda_+RT$ for dyadic $1\le T\le R^p$. In this proof $T$ denotes a shell label, also one on the core. On a piece $S$ put
\[
 M_0=RT,\quad a_S=T^{-a_*},\qquad m_S=M_0a_S=RT^{-\ell}\ge1 .
\]
Its length is $O(M_0)$ and the cap at most $a_S$. Let $F_S(\zeta)$ be the expected increment on the younger process in $S$ with just the specified older points $\zeta$, using their actual edges even from outside. Then
\begin{equation}\label{eq:shellcut}
 \left\|F_W-\sum_S F_S(\xi|_{\mathcal O})\right\|
 \lesssim (1+N_0)^c R^{1-p}\log(2R).
\end{equation}
Remove crossing younger edges and their cofaces in both states. The younger half-line bound applies with polynomially many specified completions. Glue the pieces to the exterior along the shared older vertices and possibly $z$, using the gluing estimate in Section~\ref{sec:cuts}. In the exterior with all older vertices the insertion has at most $N_0$ neighbors and no younger neighbors. This proves \eqref{eq:shellcut} without a homological independence assumption.

For $j$ specified vertices the increment costs at most $c(1+j)^c m_S$ in uniform norm. Deleting any selection of them changes it by at most
\[
 c(1+j)^c\left(1+\sum_{\rm deleted} L_S(z')\right),\qquad
 L_S(z')=\min\left(m_S,\int_S A_U((y-x')/r)\dd y\right).
\]
Indeed one can bound by insertion faces in both states, or by deletion faces in both states. Charge to the youngest random vertex, take the smaller bound for each deletion and telescope. This also works with arbitrary edges among the specified vertices and apex, retaining their true rule toward younger random vertices.

Writing $D'=|x'-x|/r$ gives a summable estimate.
\begin{equation}\label{eq:Lsum}
 L_S(z')\lesssim RT^{-\ell}(1+D'/T)^{-a_*},
 \qquad \sum_S L_S(z')\lesssim R(1+D')^{-\ell}.
\end{equation}
For $D'$ larger than a constant times $T$ use $r\ge R$ and integrate the distant cap. Otherwise use $m_S$. In the sum below $T\asymp D'$ the power of $T$ is $a_*-\ell=1$, and above it the sum is geometric. Thus, over older points on the line,
\begin{equation}\label{eq:far}
 \int_{D'>D_1}\Big(\sum_S L_S(z')\Big)^q\dd x'\dd v
 \lesssim_q R^{q-p}(1+D_1)^{1-\ell q},\qquad D_1\ge0,
\end{equation}
since $\int_0^u r\dd v\lesssim R^{-p}$. For sums over $\mathcal O$, the same moment bound holds with any fixed polynomial factor in $1+N_0$, by the power-sum inequality and insertion.

With zero older points, or one already adjacent at birth, complete each piece with fresh marks below $u$. Use the artificial caps toward the apex or apices just on those fresh points. Their count has bounded moments since $M_0u\le1$. Deleting them costs $O(1+R^{1-p}T^{1-\ell})$ in mean by integrating the first bound in \eqref{eq:Lsum}. With one apex the total variation of its two caps on $S$ is $O(a_S)$. Use $l=(M_0/a_S)^\gamma$ in \eqref{eq:freeze}, giving $O(R^\gamma T^{\gamma-1})$, or the smaller direct bound $O(m_S)$ if $l>M_0$. Summing, using $1-p<\gamma$ and the cap tail outside $I$ of integral $O(1)$, proves \eqref{eq:empty}. Removing all past points with \eqref{eq:far} and \eqref{eq:shellcut} gives \eqref{eq:one}. In particular the second moment is $O(R^{2-p})$ because $2\gamma<2-p$.

With one adjacent older point the cap variations for both apices together are bounded. Use $l=M_0^\gamma$ or the direct bound. By the frozen maximum formula both the integrated increment and the true one cost $O(m_S)$ on the piece. In addition to the completion cost the error is thus
$O(\min((RT)^\gamma,RT^{-\ell}))$. These powers meet at $T=R^{(1-\gamma)/(\ell+\gamma)}$, with value $R^{1-\delta_0}$. Both sides sum geometrically. The piece sum with this one point differs from $G_W+K_W(z,z')$ by $O(R^{1-\delta_0})$ uniformly in $r/R$.

Call a point near if $D'\le\lambda_-R^\delta$. Its true birth reach is at least $\lambda_- r R^p$, so it is adjacent already at birth. The near count has mean $O(R^{\delta-p})$. Delete the other points from the pieces with \eqref{eq:far}, and compare to $G_W$ plus the raw near pair sum. With no near points use the empty estimate, and with one use the preceding adjacent estimate. With two or more use $R$ times a polynomial in the count. The expectation of any fixed polynomial of the near count on that event is $O(R^{2\delta-2p})$. This gives the first four powers in \eqref{eq:err}, apart from cut costs already covered by its last term.

Finally,
\begin{equation}\label{eq:lensenv}
 \norm{K_W}/R,\ \norm{J}\ \lesssim (1+|z_0|/w)^{-\ell}.
\end{equation}
In scaled coordinates split at $|t|=|z_0|/2$. On the outer part integrate $(1+|t|)^{-a_*}$. On the inner part the maximum is at least both $|t|$ and $|z_0|/(2w)$. This proves the bound. The full absolute older compensator costs $O(R^{1-p})$. The far raw sum has $q$th moment bounded by a constant times the second term on the right of \eqref{eq:err} plus $R^{q(1-p)}$. Indeed \eqref{eq:far} applies to the envelope, and for $a\ge0$ a Poisson sum of weights $a$ has $q$th moment $O_q(\int a^q+(\int a)^q)$ with intensity integrals. Apply insertion to one factor, bound the $(q-1)$st power of the enlarged sum by the separate powers times a constant and use H\"older. This accounts also for compensation outside $\mathcal O$.

For the common bound let $\gamma$ range over $[\gamma_-,\gamma_+]$ close to $2/3$. Put $R_\pm=u^{-\gamma_\pm}$, $r_\pm=v^{-\gamma_\pm}$, $p_0=1/\gamma_+-1$, $\ell_0=1/(1/\gamma_--1)$. The older regions are contained in the one for $\gamma_+$ since $rR^p=u^{-1}(u/v)^\gamma$. Use a common near set
\[
 |x'-x|\le\lambda_- r_- R_+^{1/10}.
\]
This implies adjacency throughout and has mean $O(R_+^{1/10-p_0})$. All cut, empty and adjacent errors hold pathwise in the specified points with locally uniform constants. For the far deletion and pair sums take the supremum in the summed envelope \eqref{eq:Lsum} or \eqref{eq:lensenv}, bounded by $cR_+(1+|x'-x|/r_+)^{-\ell_0}$. On the far set we may replace $\ell_0$ by $\ell_0-1/4$ at cost of the extra factor
$C R_+^{-1/40}(r_+/r_-)^{1/4}$.
The $q$th power integral is at most
\[
 c R_+^{q-q/40}\int_0^u v^{-\gamma_+-q(\gamma_+-\gamma_-)/4}\dd v .
\]
Use the full envelope for the first moment of the compensator. At the central parameters and $q=2$ this far power is $2-1/20-1/2<3/2$. The powers from zero, one and several near points and from cuts are respectively $4/3,\,2(1-1/4)+1/10-1/2,\,2+2/10-1,\,1$ up to logarithms. All inequalities against $1/\gamma_+$ remain strict on shrinking the interval and taking $q>2$ sufficiently close to two. This proves the common assertion.
\end{proof}

\paragraph{A direct interpretation of the contact order.}
For two prescribed insertions $z,z'$ of fixed shape $w>1,z_0$ with $R\to\infty$ and both ends of the window at distance $\gg R$ from $x$ (distance divided by $R$ tending to infinity), write $\Delta_z$ for add-one difference. Then
\[
 R^{-1}\E\Delta_z\Delta_{z'}P_W\longrightarrow J(w,z_0)
\]
uniformly on $T$. The two apices are adjacent at birth eventually. Apply \eqref{eq:shellcut} with the older insertion retained. Removing random past points from the pieces costs $O(R^{1-p}+\log(2R))$ in first mean by \eqref{eq:far} at power one and the bounded past count moments. The one-adjacent-point estimate leaves $G_W+K_W+o(R)$. Subtract the ordinary insertion, whose mean is $G_W+o(R)$ by \eqref{eq:one}, and use \eqref{eq:hold} on the missing spatial tails. Thus \eqref{eq:departure} concerns a mixed change of actual ranks, with the large-radius limit taken before shrinking the displacement offset.

\begin{cor}\label{cor:q}
Let $A_W$ denote $F_W-G_W$ when $p>1/2$ and $F_W-G_W-J_W$ otherwise. Then $V_W=\int_W A_W\dd\hp$ and
\[
 \sup_{W,x}\int_0^1 \E\norm{A_W(x,u)}^q\dd u<\infty
\]
for some $q>2$ if $p>\sqrt2-1$, and for some $\nu<q<2$ if $p<1/2$. On the diagonal rectangle with varying exponent use $U_W-Q_W$ throughout the small exponent interval, with the common $q>2$ bound.
\end{cor}
\begin{proof}
Use \eqref{eq:mart}. In \eqref{eq:one}, $2-p<\alpha$ if $p>1/2$. At $q=\nu$ in \eqref{eq:err}, $q-p=\alpha$ and all powers are strictly below $\alpha$ for $p<1/2$, including $\nu\gamma<\alpha$. At two the empty power requires $2\gamma<\alpha$, or $p>\sqrt2-1$. The other savings from $2-p$ are $(2-p)/5$, $2p/(1+2p)-p/5$, $3p/5$ and $p$. Each exceeds $1-2p$ for $\sqrt2-1<p\le1/2$. Strictness permits perturbing $q$.
\end{proof}

\subsection{The interval ends}\label{sec:ends}
Define $T_W=CR-G_W$, $D_W=\int_W T_W\dd\Lambda$. The identity
\begin{equation}\label{eq:transfer}
 P_W-nm-CS_n=U_W+\E P_W-nm+D_W-\int_W T_W\dd\Pi
\end{equation}
uses a \emph{raw} last sum. Integrating first in $x$ yields
\[
 D_W=\int_\R f(t)\int_1^\infty\alpha R^{-\alpha}\min(n,R|t|)\dd R\dd t
     =Dn^{1-p}+O(1).
\]
Indeed extending the radius integral down to zero costs $O(1)$ by the first absolute spatial moment. Also $T_W=R[H(x/R)+H((n-x)/R)]$ and $\norm{H(t)}\lesssim(1+t)^{-\ell}$. Subadditivity at power $p$ bounds the $p$th moment of the norm of the raw sum by
\[
 c\int_1^n R^{-1}\log(1+n/R)\dd R+cn\int_n^\infty R^{-2}\dd R=O(\log^2(2n)).
\]
For a sufficiently small fixed interval around $2/3$ the raw sum is still $\op(\sqrt n)$ uniformly. Bound by $R_+$ and decay $\ell_0$ as in Lemma~\ref{lem:pred}, and use power $1/2$. The resulting bound on its half moment is at most
$C n^{(1/2-p_0)_++(1-\ell_0/2)_+}\log^2(2n)$ by the same integration, with exponent less than $1/4$.

To obtain the deterministic error keep $R\le X$ first. The mean for these points differs from length times its density by $O(X^{1-p})$ by the younger half-line cut and tiling. Restore larger radii in increasing radius order. Each insertion sees only younger points, so its integrated mean contribution is $\int_{W,R>X}G_W\dd\Lambda+O(n X^{\gamma-\alpha})$ by \eqref{eq:empty}. Divide by length and send length to infinity at fixed $X$, using domination by $cR$ to replace $G_W$ by $CR$ in the density. Subtract this density relation, noting that the missing integral for $R\le X$ is $O(X^{1-p})$ by \eqref{eq:hold}. Thus
\[
 \norm{\E P_W-nm+D_W}\lesssim X^{1-p}+nX^{\gamma-\alpha}.
\]
Taking $X=n^{1/(2-\gamma)}$ proves \eqref{eq:mean}. Its exponent is below $1/\nu$ because $2-\gamma-(1-p)(1+2p)=p^2(1+2p)/(1+p)$, and below $1/2$ for $p>\sqrt2-1$. In particular $\E P_W-\int_WG_W\dd\Lambda$ is additive in length up to this error. This last cancellation will be needed in the spatial comparison.

\subsection{A preliminary supremum bound}\label{sec:grid}
We shall use either the fixed triangle or the rectangle of $(\beta,\gamma)$ in Corollary~\ref{cor:q}. In the latter case write $V_W=U_W-Q_W$ throughout. The following elementary observation also controls finite precision.

\begin{lemma}\label{lem:edge}
Fix $\gamma$. In a graph containing the edges at $\beta/2$ and contained in the graph at $2\beta$, adding one edge from the difference of these graphs to the flag filtration at a queried time changes the birth cycle space or the death boundary space by at most a constant in dimension. The constant is locally uniform in $\gamma$.
\end{lemma}
\begin{proof}
The cycle space grows by at most one. Let $s<u$ be the marks of the disputed edge. Its distance is at least $(\beta/4)s^{-\gamma}u^{\gamma-1}$. A common neighbor of mark $v>u$ must have $v\le8^{a_*}u$ by the two reaches at $2\beta$. Common neighbors of marks at most $c_1u$ on either side of the endpoint of mark $u$ form one clique per side at $\beta/2$ if $c_1^{\gamma-1}\ge4$. Indeed two on one side of marks $v\le w$ have separation at most $\beta v^{-\gamma}u^{\gamma-1}\le(\beta/4)v^{-\gamma}w^{\gamma-1}$. The remaining neighbors lie within $C\beta/u$ of that endpoint and have mutual reach at least $c\beta/u$ at $\beta/2$. Thus they too split into boundedly many cliques. Two adjacent common neighbors give the same new triangle boundary up to orientation modulo old boundaries, by the two old triangles using their joining edge. The dimension increase is at most the number of common-neighbor components.
\end{proof}

\begin{lemma}\label{lem:grid}
With the applicable $q$ of Corollary~\ref{cor:q},
\begin{equation}\label{eq:grid}
 (\E\norm{V_W}^q)^{1/q}\lesssim_q(\sqrt n+n^{1/q})\log(2n),\qquad n\ge1.
\end{equation}
On a sufficiently fine polynomial mesh the uniform interpolation error of $P_W$ is $\Op(1)$ in either parameter domain. The same holds after subtracting $nm+CS_n$ and optionally $Q_W$.
\end{lemma}
\begin{proof}
First take a deterministic net of $N$ coordinates. Use the $\ell^r$ norm $|\cdot|_*$ with $r=\max(2,q,\log(2N))$, equivalent within a fixed factor to the maximum. For $\phi(x)=|x|_*^q$ the remainder after the linear term at $x$ for a step $y$ is bounded above by
\[
 c_q r
 \begin{cases}
 |y|_*^q,&q\le2,\\
 |x|_*^{q-2}|y|_*^2+|y|_*^q,&q>2 .
 \end{cases}
\]
Indeed the Hessian form off zero is bounded above by $c_qr|x|_*^{q-2}|y|_*^2$ by differentiating the power sum and applying H\"older. Use this for $|y|_*\le |x|_*/2$, and triangle and gradient bounds otherwise. Apply the chain rule between jumps and compensate jump remainders in the integral of Corollary~\ref{cor:q}. Linear terms cancel by predictability. If $A$ is the terminal $L^q$ norm in $|\cdot|_*$, earlier norms are at most $A$ by conditional Jensen. H\"older and the integrated $q$th moment give $A^q\lesssim_q rn(1+A^{q-2})$ for $q>2$ and $A^q\lesssim_q rn$ otherwise. The finite-window calculations have all required moments by count bounds and clipping. This proves \eqref{eq:grid} on polynomial nets.

Take mesh $\epsilon=n^{-K}$ including endpoints. For any prescribed $A_0$ first exclude a mark below $n^{-B_0}$ at cost $n^{1-B_0}$, choosing $B_0$ sufficiently large. For a fixed bin of threshold and exponent, the distance interval allowing a changed edge has length at most $C n^{B_0}\log(2n)\epsilon$ by the mark ratio. Conditional on the marks and count, three prescribed forest edges all change in that bin with probability at most $(C n^{B_0-1}\log(2n)\epsilon)^3$, by revealing positions out from roots. Any four distinct edges contain a forest of three. Summing over $O(\epsilon^{-2})$ bins and an expected $O(n^6)$ choices of forest gives failure $O(n^{-A_0})$ after increasing $K$. This covers fixed exponents too, for birth and death separately. Inside each bin all graphs lie between the graphs at half and twice the reference threshold at a fixed corner exponent, since $n^{B_0\epsilon}=1+o(1)$. Compare through the lower corner and use Lemma~\ref{lem:edge}. The exceptional event costs arbitrarily little in fixed moments for ranks by the polynomial count bound.

The mean is Lipschitz with constant $O(n)$. The clipped terms made from $G_W,K_W$ are H\"older of a fixed positive order by \eqref{eq:hold}, with extra factors $1+|\log u|+|\log v|$ allowed for varying radii. This follows by measuring changes of the nonzero scaled distances in logarithms before taking the maximum. The crude integration length $n$ and integrable powers of mark logarithms give constants with polynomial moments in $n$. For $CS_n$ use first moments only, since $\int_0^1u^{-\gamma_+}(1+|\log u|)\dd u<\infty$. Increasing $K$ proves the assertions by linear interpolation on triangulated cells.

Use the nodes of a nested sequence of deterministic meshes, dense also on each boundary face and containing every corner. Equation~\eqref{eq:mart} holds simultaneously on this countable set. For each finite configuration, approaching a parameter coordinatewise from above within the domain preserves present edges and eventually excludes every absent edge. The same limits hold for the conditional averages by the polynomial count bound. Thus suprema and distances to continuous interpolants can be measured on the countable set. In moduli of continuity one may use strict distance $<\eta$ to pass to the same set. All uniform-topology laws use the measurable, piecewise affine interpolants in $C(T)$ or in the continuous-function space on the rectangle.
\end{proof}

In particular for $p<1/2$, $\norm{V_W}=\op(s_n)$. To reach either Gaussian scale we will remove the logarithmic loss in \eqref{eq:grid}.

\section{Ordered pair fluctuations}\label{sec:pairs}
\begin{lemma}\label{lem:signs}
Let $I_2(k)$ denote integration with the two ordered compensated differentials of \eqref{eq:UV}. For continuous kernels indexed by a fixed compact triangle or rectangle suppose $|k_\theta|\le a$ and $|k_\theta-k_{\theta'}|\le a|\theta-\theta'|^\sigma$ with deterministic envelope $a$. Then
\begin{equation}\label{eq:chain}
 \E\norm{I_2(k)}\le4\int a\dd\Lambda^2,\qquad
 (\E\norm{I_2(k)}_{C^\tau}^2)^{1/2}
 \lesssim_{\sigma,\tau} \left(\int a^2\dd\Lambda^2\right)^{1/2},\quad 0<\tau<\sigma.
\end{equation}
Here $C^\tau$ includes the sup norm and H\"older seminorm.
\end{lemma}
\begin{proof}
Expand the four terms for the first bound. For the second, replace both differentials by $\Pi-\Pi'$ with one independent copy, still off the diagonal. Conditional expectation given $\Pi$ recovers the original integral. Given the superposition, the labels are independent fair signs. The sign polynomial of directed coefficients $k_{ij}$ has $L^h$ norm at most $c h(\sum |k_{ij}|^2)^{1/2}$ for $h\ge2$. Randomly split indices into two classes, keeping edges from the first to the second, and multiply by four before averaging the split. For each split apply the linear sign bound $c\sqrt h$ twice with Minkowski on the sum of squares. The linear bound follows by the moment generating function estimate $\prod\cosh(ta_i)\le e^{t^2\sum a_i^2/2}$.

On dyadic nets at level $j$ include parent and neighboring links of length $O(2^{-j})$, in number $O(2^{2j})$. Using $h=j+2$ for their maximum gives conditional second norm at most $C(1+j)2^{-j\sigma}(\sum a_{ij}^2)^{1/2}$. Summing with weights $2^{j\tau}$ and including a base value bounds the H\"older norm, by joining two points through their nets at the scale of their distance. Average over the superposition by insertion and use Jensen. Restriction and completion give the bound for square integrable envelopes. The same argument with linear signs works for a single compensated integral.
\end{proof}

\subsection{Radial truncation and connected moments}
The ordered intensity in $x,R,w,z_0$ is exactly
\begin{equation}\label{eq:intensity}
 dx\,R^{-1-\nu}\dd R\dd M,\qquad x,x+Rz_0\in W .
\end{equation}
This follows by the change $r=Rw$, $x'=x+Rz_0$. By \eqref{eq:hold} and the proof of \eqref{eq:lensenv} a common H\"older envelope is
$cR(1+|z_0|/w)^{1-a'}$ with $a'=a_*(1-\sigma)>2$. Its shape factor is integrable and square integrable against $M$. At $x=na$ for $0<a<1$ and fixed shape, the second-center indicator tends to one and $K_W/R\to J$ whenever $R/n\to0$.

For $\nu<2$, the contribution $R<\epsilon s_n$ has expected squared sup norm $O(n(\epsilon s_n)^{2-\nu})$ by \eqref{eq:chain}, and $R>A s_n$ costs $O(n(A s_n)^{1-\nu})$ in first norm. On the intervening band restrict to bounded shapes $w,|z_0|\le B$ with vanishing normalized first norm cost as $B\to\infty$. The second bound of \eqref{eq:chain} gives tightness on the band. At $\nu=2$ discard $R>\sqrt n$ at first norm cost $O(\sqrt n)$. Below this cutoff the expected squared H\"older norm is $O(n\log n)$, with vanishing normalized tail in shape. This proves tightness in the uniform topology with the stated approximations.

For use also with changing exponents we give the moment argument of \cite[Lemma 5.1]{G} in pair form. On bounded shapes expand a scalar contrast to order $j$. Partitions of the $2j$ slots identify equal points across rows, never within a row. Singleton blocks cancel between the two differentials, and nonsingletons use point measures throughout, by insertion. Connected groups of rows factor, so cumulants are given by connected partitions. With $l$ distinct points, $2\le l\le j$, and smallest radius in $[B_0,2B_0]$, all radii are comparable to $B_0$ and the centers are within $O_{j,B}(B_0)$ of the first. The intensity is therefore
\begin{equation}\label{eq:conn}
 O_{j,B}(n B_0^{l-1-l\alpha})=O_{j,B}(n B_0^{-1-lp}).
\end{equation}
On the stable band the normalized weights are bounded. Terms with $l>2$ vanish by \eqref{eq:conn}. With $l=2$ there is only the identical ordered pair, giving by \eqref{eq:intensity} the cumulants of a compensated Poisson integral of $\rho vJ$ on the retained band and shapes with intensity $\rho^{-1-\nu}d\rho\dd M$. Bounded jumps and finite intensity give moment determinacy. The linear version of \eqref{eq:chain} controls the limiting small jumps and direct absolute integration controls the large jumps. Thus the continuous field can itself be realized by the compensated Poisson integral in \eqref{eq:nu}.

At criticality the variance below the cutoff $1\le R\le\sqrt n$ and on the retained shapes is the integral of the squared kernel, with just one possible matching. Substitute $R=n^a$, $0<a<1/2$, to get the normalized limit $\frac12\int(vJ)^2\dd M$ on those shapes by dominated convergence. The part above $\sqrt n$ tends to zero after normalization in first mean and can still contribute to the variance, as in \eqref{eq:actual}. For any cutoff $1<T_0\le n$ and $j>2$ the absolute connected contribution on bounded shapes with weights bounded by $cR$ is
\begin{equation}\label{eq:cum}
 O_{j,B}\left(n\sum_{B_0\le T_0}B_0^{j-1-l/2}\right)=O_{j,B}(nT_0^{j-2})
\end{equation}
over dyadic $B_0$, since $j-1-l/2\ge j/2-1>0$. At $T_0=\sqrt n$ normalized cumulants vanish. Gaussian moment determinacy and removal of the cutoffs prove $Q_W/s_n\Rightarrow Y$ in the last two rows of Theorem~\ref{th:main}.

\section{The spatial Gaussian remainder}\label{sec:block}
We prove a summable comparison under splitting the observation interval. In this section use either the fixed triangle with $p>\sqrt2-1$, or just the diagonal on the small $(\beta,\gamma)$ rectangle of Lemma~\ref{lem:pred}, where we always remove $Q_W$. For the latter it suffices to prove $\norm{V_W}=\Op(\sqrt n)$. All windows, including children of a split, use their own clipping and centering.

\subsection{A single split}
For a parent of length $l\ge2$ let $\Delta V$ be its value minus both child values at any deterministic cut. For some $e_0>0$ we claim
\begin{equation}\label{eq:split}
 \big(\E\norm{\Delta V}^2\big)^{1/2}\lesssim l^{1/2-e_0}.
\end{equation}
The $L^q$ bound with $q>2$ is $O(\sqrt l\log(2l))$ by Lemma~\ref{lem:grid}, also for unequal children since lengths below one cost bounded moments. By interpolation it suffices to save a power in first mean.

For the fixed triangle use the actual radii. For the rectangle use the largest radii, with exponent $\gamma_+$, throughout the estimates of this subsection. Denote the corresponding exponent parameters in either case by $\bar\gamma,\bar p,\bar\alpha$, and radii by $\bar R,\bar r$. The largest graph contains all others. The probability of any $\bar R>X=l^{3/4}$ is at most $lX^{-\bar\alpha}$, a negative power. On this event apply H\"older to the whole $\Delta V$. On its complement, by Section~\ref{sec:ends},
\[
 \Delta U=\Delta P-\Delta\int G\dd\Pi+O(l^{e}),\qquad
 e=\sup_\gamma (1-p)/(2-\gamma)<1/2.
\]
The supremum here uses the parameter set in force. The truncated cut bounds the first term in expected sup on this event by $O(X^{1-\bar p})$. The raw integral difference costs the same, since integration over center and missing length across the cut costs $O(\bar R^2)$ per mark by \eqref{eq:hold} with $a_0>2$. Both powers are below $1/2$.

When subtracting $Q$, bound $\Delta Q$ unconditionally. Use a different split at $\bar R=l^{13/20}$ for the smaller radius. Above it \eqref{eq:chain} in first mean costs $O(l^{1-(13/20)2\bar p})$ by \eqref{eq:intensity} in the barred coordinates. Below it use the second bound of \eqref{eq:chain}. In the barred shape coordinates $w=\bar r/\bar R,\ z_0=(x'-x)/\bar R$ an envelope for the difference including its H\"older bound is
\[
 c\bar R\int_\R (1+\max\{|t|,|t-z_0|/w\})^{-a'}
 \ind\{\dist(x,\text{cut})\le\bar R(|z_0|+|t|)\}\dd t
\]
times at most $C(1+\log\bar R+\log w)$ in the varying case. Indeed either the centers straddle the cut or the integration point lies across it from $x$. Changes of log distances in the actual radii are controlled by mark logarithms, and \eqref{eq:hold} allows $a'=a_0(1-\sigma)$.
Take $\zeta=3/8<\bar p$ and $a'>2+\zeta$. When squaring bound one integral by a constant. Integration in $x$ costs at most $c l(\bar R/l)^\zeta(|z_0|+|t|)^\zeta$. The remaining $dt\dd M$ integral, even with log powers of $w$, is finite by $z_0=t-wv$ since the cost in $w$ is at most $w^{1+\zeta}$ before logarithms. The expected squared norm below the split thus costs at most
\[
 C\log^2(2l)\,l^{1-\zeta}\int_1^{l^{13/20}}R^{-2\bar p+\zeta}\dd R
 \lesssim\log^2(2l)\,l^{1-(7/20)\zeta+(13/20)(1-2\bar p)} .
\]
Here $\bar p\le1/2$ when this estimate is used. The last power is strictly below one, and the high-radius first moment power strictly below $1/2$, already at $\bar p=\sqrt2-1$. This proves \eqref{eq:split}.

\subsection{Summing the errors without a logarithm in the number of windows}
Let $X_i$ be independent copies of a centered split error of length $l$ or of $V$ on a fixed block, and let $A_i=\norm{X_i}$. Use coordinates $(\log b,\log d)$ or $(\log\beta,\gamma)$ on a fixed bounded domain. For each copy there is a finite positive measure $\mu_i$ on affine half-planes and a random $H_i\ge0$ such that
\begin{equation}\label{eq:metric}
 |X_i(t)-X_i(t')|\le
 \int|\ind_D(t)-\ind_D(t')|\dd\mu_i(D)+H_i|t-t'|^\sigma .
\end{equation}
Indeed each edge test is a closed half-plane in the appropriate coordinates by \eqref{eq:rule}. Give it weight one plus the number of possible triangles containing it, for each relevant graph. Changed triangles require a changed edge. Add the expected measures for centering. The clipped terms have the H\"older bounds used in Lemma~\ref{lem:grid}. Every fixed moment of $A_i,\mu_i(\mathrm{all}),H_i$ is polynomially bounded in $1+l$. This representation accommodates crossing entrance lines when the exponent varies.

Condition on the copies and consider the sum with independent fair signs. Its increments are sub-Gaussian for the metric $d^2(t,t')=\sum_i(X_i(t)-X_i(t'))^2$. Write $S^2=\sum_i A_i^2$ and $B_*=\sum_i2A_i(\mu_i(\mathrm{all})+H_i)$. The squared metric is bounded by the sum of \eqref{eq:metric} with weights $2A_i$. At distance $\epsilon$ the covering number is at most $C(1+B_*/\epsilon^2)^C$. To see this, partition into Euclidean cells of diameter at most $c(\epsilon^2/B_*)^{1/\sigma}$ for $B_*>0$. Within a cell any two members of an $\epsilon$-packing must be separated by a random half-plane with probability at least $c\epsilon^2/B_*$ under the normalized weighted measure, unless the measure vanishes and no such pair exists. For a packing of size $m\ge2$, $O(1+(B_*/\epsilon^2)\log(2m))$ independent draws distinguish all pairs with positive probability by a union bound. An arrangement of $k$ lines has $O((1+k)^2)$ sign patterns including faces and vertices, by inserting lines one by one. Hence $m\lesssim (1+(B_*/\epsilon^2)\log(2m))^2$, which implies the asserted polynomial bound including all cells. The case $B_*=0$ is constant.

The diameter is at most $2S$. Successive nets at scales $2^{-j}S$, with each expected maximum of links bounded by the scale times a constant times the square root of the log of twice their number, give
\begin{equation}\label{eq:entropy}
 \E_{\rm signs}\Big\|\sum_i\varepsilon_i X_i\Big\|
 \lesssim S\big(1+\sqrt{\log(1+B_*/S^2)}\big).
\end{equation}
Include a base value of cost at most $S$ and interpret zero by continuity. The sums are continuous in their conditional metric by finite dimensionality. For a class of differences containing zero use its metric diameter in place of $S$, since squared covering counts at half the distance suffice.

Symmetrization by subtracting an independent copy, Jensen and the triangle inequality cost a factor two. For $k$ copies of a split error, $\E S^2\lesssim k l^{1-2e_0}$ and $\E B_*\lesssim k(1+l)^c$. Bound the square root logarithm by $C_\epsilon(1+(B_*/S^2)^\epsilon)$ and use H\"older with small fixed $\epsilon>0$ to get
\begin{equation}\label{eq:merge}
 \E\Big\|\sum_{i=1}^k \Delta V_i\Big\|\lesssim\sqrt k\,l^{1/2-e_1}
 \quad\text{for some }e_1>0.
\end{equation}
In particular for fixed blocks the expected norm of a sum of $k$ copies of $V$ is $O(\sqrt k)$, also on the exponent rectangle.

For the triangle, fixed blocks satisfy a functional central limit theorem. Here \eqref{eq:metric} uses just two measures on coordinate entrance times. The expectation of each weighted measure $2A_i\mu_i$ is atomless since fixed positive times have zero entrance probability. The empirical cumulative functions divided by $k$ converge uniformly to their expectations, by the scalar law of large numbers on partitions of arbitrarily small expected mass. Also $k^{-1}\sum 2A_iH_i$ is tight. Consequently the diameter in $d/\sqrt k$ of the class of differences for $|t-t'|<\epsilon$ tends to zero in probability as $k\to\infty$ then $\epsilon\downarrow0$. Apply the difference version of \eqref{eq:entropy} with $B_*/k$, passing to expectations by uniform integrability from the fixed-block moments. Symmetrization gives asymptotic equicontinuity. For the sum divided by $\sqrt k$, the interpolation error is bounded by its modulus at twice the mesh diameter and tends to zero in probability on a vanishing mesh. The vector central limit theorem and equicontinuity give convergence of these interpolants to the continuous Gaussian limit.

\subsection{Assembly and independence}
Group unit intervals into dyadic blocks, merging siblings. On each scale $l$ the full split errors are independent, so \eqref{eq:merge} divided by $\sqrt n$ costs $O(l^{-e_1})$. Merge the binary remainder blocks and any fractional end from smallest to largest. Their successive parent lengths are bounded by twice successive powers of two. By the unequal-split bound \eqref{eq:split} and bounded moments below length two this costs $O(n^{-e_0})$ after normalization, reducing $e_0$ if necessary. Hence approximation by full blocks of fixed dyadic length $l_0$ has normalized expected uniform error $O(l_0^{-e_1})+o_n(1)$, the incomplete last block being negligible at fixed $l_0$. In particular
\begin{equation}\label{eq:rect}
 \E\sup_{\beta,\gamma}|U_W-Q_W|\lesssim\sqrt n
\end{equation}
on the small diagonal rectangle.

For the fixed triangle, normalized coordinate standard deviations are uniformly bounded along dyadic lengths, since the two independent children preserve the normalized standard deviation and \eqref{eq:split} costs $O(l^{-e_0})$ per doubling. Cauchy--Schwarz gives the same summable bound on changes of normalized covariances. The block approximation holds in coordinate $L^2$ uniformly by independence at each scale and \eqref{eq:split}. This proves \eqref{eq:Sigma} for all lengths, including the dyadic rate. The fixed-block central limit theorems and uniform approximation now give $V_W/\sqrt n\Rightarrow\Ga_\Sigma$ by finite-dimensional convergence and asymptotic equicontinuity.

Scaling the compensated Poisson exponent gives $Z_n\Rightarrow Z_\alpha$. The discarded part with $R\le\epsilon n^\gamma$ has normalized variance $O(\epsilon^{2-\alpha})$. The bounded-shape pair approximations use radii at most a constant times $s_n$ in the stable case or $\sqrt n$ at criticality, both $o(n^\gamma)$. Also discard pairs with smaller radius below a fixed $B$, automatic eventually on a fixed stable band and negligible at criticality by \eqref{eq:chain}. In each fixed spatial block replace $V$ at a finite list by its conditional expectation given the points of radii at most $B$. The squared error per block tends to zero as $B\to\infty$ by conditional $L^2$ convergence, and independent centered errors add in variance. Thus the retained terms use disjoint radius sets. Factor their characteristic functions and remove the cutoffs by the proved bounds, taking the block size fixed before sending $B$ to infinity. Marginal tightness supplies joint tightness on the continuous-function spaces, where countable evaluations determine the laws. Together with \eqref{eq:transfer} this proves the convergences in Theorem~\ref{th:main}.

\subsection{A covariance lower bound from individual bars}\label{sec:floor}
For a nonzero contrast on distinct pairs the score of a single bar is
\[
 g_v(x,y)=\sum_i v_i\ind\{x\le b_i,\ y>d_i\}.
\]
It is nonzero on an open box with $0<x<y$. Take $x$ just below the largest active birth and above all smaller active births, then vary $y$ across the distinct deaths of that birth. Use Lemma~\ref{lem:bar} and place periodic copies of the boxes far enough apart that occupants of different copies cannot touch at $U$. Expose the exterior. Copies protected against all exterior neighbors occur in expected number at least $cn$, by the finite exclusion area. Reveal unprotected contents. For each protected copy reveal whether every box has count at most one, exposing all contents on failure. On success pre-sample locations and marks even in empty boxes, leaving independent Bernoulli occupancies with fixed parameters in $(0,1)$.

On one such finite cube the isolated rank contrast vanishes on subsets of size at most two and equals $g_v(x,y)$ on the full subset. Its squared distance from degree-at-most-two polynomials is at least $c|g_v(x,y)|^2$. Indeed coefficients of a multilinear quadratic are determined by those small subsets and each evaluation is controlled by the weighted cube norm. All subtractions in $V$ have degree at most two on these occupancies, even with cross-copy terms. Products of centered Bernoulli variables on different subsets are orthogonal. The degree-three and higher contributions from distinct protected copies therefore add in conditional variance. Averaging gives strict positivity in \eqref{eq:Sigma}, finishing Theorem~\ref{th:main}.

More generally, in any open part of $L<x<y<U$ one can fix a smaller rectangle $D_*$ and a constant $c>0$ such that for all step scores formed by rectangle differences there,
\begin{equation}\label{eq:floor}
 \Var(\Ga_\Sigma[g])\ge c\int_{D_*}g(x,y)^2\dd x\dd y .
\end{equation}
Here the Gaussian evaluation is the corresponding linear combination of rank evaluations. Use the same boxes for all partitions and the density bound in Lemma~\ref{lem:bar}. This is a variance bound after quadratic subtraction. The impossibility for arbitrary predictors in Section~\ref{sec:obs} will require a different argument.

\subsection{Raw covariance}
For $g_\theta(a,r)=\int_0^1 f_\theta((y-a)/r)\dd y$ the uncorrected covariance satisfies
\begin{equation}\label{eq:raw}
 n^{\alpha-3}\Cov(P_W(\theta),P_W(\theta'))\longrightarrow
 \int_0^1\int_0^\infty g_\theta(a,r)g_{\theta'}(a,r)\alpha r^{-1-\alpha}\dd r\dd a .
\end{equation}
Indeed use \eqref{eq:mart} and set $x=na,\ R=nr$. Then $F_W/n\to g_\theta(a,r)$ in second mean by \eqref{eq:one}, with second norm bounded by $c\min(1,r)$ by the insertion charge. Dominated convergence applies. Each diagonal constant is positive by the plateau. Standardizing the raw centered count by its true standard deviation gives zero in probability, since $(3-\alpha)/2>\gamma$ and $1-p<\gamma$. Moreover $P_W-nm-CS_n$ has infinite variance whenever $C\ne0$ at the chosen coordinate, since $P_W$ is square integrable and $S_n$ is not. Section~\ref{sec:move} computes the asymptotic covariance of the clipped correction at and near criticality.

\section{Diagrams and adaptive validation}\label{sec:select}
\subsection{The topology on diagrams}
Use bars $[x,y)$ of positive length. At a finite sequence of times the differences of ranks between consecutive births are dimensions of successive image quotients. They are nonincreasing in the later time by the induced surjections. Their drops and remaining mass give nonnegative bar multiplicities and telescope to the ranks. Restrict to bars meeting $[L,U]$, censor earlier births at $L$ and later deaths at an isolated value $\infty$. Let $\mathsf N_n$ be this counting measure.

For a finite signed point measure $\mu$ on such bars use the quadrant discrepancy norm $\norm{\mathcal R\mu}$, where
$\mathcal R\mu(b,d)=\mu\{x\le b,\ y>d\}$.
Differences determine the measure locally away from the diagonal and on the censored boundaries, so this is a norm. To represent a continuous surface $F$ in the completion, use a grid $L=t_0<\cdots<t_m=U$. Write $F_{ij}=F(t_i,t_j)$ and $\Delta_{ij}=F_{ij}-F_{i-1,j}$ for $i\le j$, with $F_{-1,j}=0$. Put mass $\Delta_{ij}-\Delta_{i,j+1}$ on $[t_i,t_{j+1})$ for $i\le j<m$ and mass $\Delta_{im}$ on $[t_i,\infty)$. The quadrant function telescopes to $F$ with both coordinates rounded down, which approximates $F$ uniformly as the mesh vanishes. Thus \eqref{eq:two} lifts isometrically to
\[
 (\mathsf N_n-n\mathsf m-S_n\mathsf c)/s_n\Rightarrow\mathsf Y,
 \qquad (\mathcal R\mathsf m,\mathcal R\mathsf c,\mathcal R\mathsf Y)=(m,C,Y)
\]
with the continuous interpolants carried into the completion by the same isometry, and likewise for \eqref{eq:three}. In fact $\mathsf m$ is a finite positive measure. Normalized expected diagrams have bounded mass by the expected number of edges per length. Take a weakly convergent subsequence on the compactification including the diagonal. Birth marginals away from $L$ and finite death marginals are bounded by constant times Lebesgue measure by the edge and triangle entrance bounds. Thus the off-diagonal quadrants give $m$ after discarding diagonal mass, using right limits at $L$. Approach diagonal queries by $d\downarrow b$ or at $U$ by $b\uparrow U$ and use continuity and absence of birth mass at $U$. Uniqueness follows by differences.

For $L\le a<b\le c<d\le U$, the count in $(a,b]\times(c,d]$ is
$P_W(b,c)-P_W(a,c)-P_W(b,d)+P_W(a,d)$. The uniform error costs at most four times the surface error. All integrals against test measures on $T$ of total variation at most one are simultaneously controlled as well. For example $\int_L^{U-\tau}P_W(t,t+\tau)\dd t$ sums the positive excess over $\tau$ of the clipped lifetimes. For a smooth compactly supported interior test $\varphi$ the diagram acts as $-\int P_W\,\partial_b\partial_d\varphi$ by integration on each quadrant.

A locally finite signed Radon measure cannot represent the diagram of $\Ga_\Sigma$, even in law on smooth interior tests. First, for rectangle increments, partition a half-open rectangle with compact closure inside $D_*$ into $j$ equal-area half-open cells. By applying \eqref{eq:floor} to every linear combination of the cell indicators, the vector of Gaussian increments has covariance at least $(c'/j)I_j$ in the positive semidefinite order. It therefore has the law of independent normals of variance $c'/j$ plus an independent Gaussian vector. Conditional on that vector, the absolute masses exceed $c''/\sqrt j$ independently with probabilities bounded below uniformly in the shifts. Their sum diverges in probability, whereas the total variation of a representing measure on the compact closure is finite.

For smooth tests supported in $D_*$, use step scores given by the lower-corner values on a refining rectangular grid, extending the tests by zero. Summation by parts moves both differences of the rank field to the test values. Mean-square continuity from the continuous covariance gives convergence in $L^2$ to $-\int\Ga_\Sigma\,\partial_b\partial_d\varphi$, and the step scores converge to $\varphi$ in spatial $L^2$. Hence \eqref{eq:floor} also bounds the variance of every linear combination of these smooth tests. In each of the $j$ cells use a rescaled copy of a fixed smooth interior bump, nonzero and bounded by one. The supports are disjoint and the squared spatial norms equal a positive constant divided by $j$. The same Gaussian decomposition gives divergence in probability of the sum of absolute evaluations, again bounded by total variation for any representing measure. This applies to the ordinary Gaussian remainder and the third field.

\subsection{Which selection laws follow}
Put $a_n=n^\gamma/s_n\to\infty$. For any measurable random query $\theta_n$ in $T$ the density-centered count in second-scale units is exactly
\begin{equation}\label{eq:selector}
 a_n C(\theta_n)Z_n+Y_n(\theta_n).
\end{equation}
If $(\theta_n,a_nC(\theta_n),Z_n,Y_n)$ converges jointly to $(\Theta,H_0,Z_\alpha,Y)$ with finite $H_0$, the limit is $H_0Z_\alpha+Y(\Theta)$. In particular convergence of the first two entries in probability to constants suffices. A selector's marginal law alone does not specify its dependence. If $a_n|C(\theta_n)|\to\infty$ in probability, dividing $P_W-nm$ there by $n^\gamma C(\theta_n)$ gives $Z_n+\op(1)$. Uniformly on $T\times[-A,A]$, $Y_n(\theta)+hZ_n$ converges in law to $Y(\theta)+hZ_\alpha$ for every fixed $A$. One may read \eqref{eq:selector} along the graph $h=a_n C(\theta)$ in this band. On a fixed compact zero set the supremum therefore converges to the supremum of $Y$ there. For varying deterministic compact graphs converging in Hausdorff distance inside the band use the supremum of the limiting continuous field over the limiting graph. The same evaluation argument applies to jointly convergent bounded contrasts.

\subsection{Matching with no supplied mean surface}
Use four disjoint intervals of length $N$ with memberships supplied, re-inducing the graph in each. Write $A=P_1-P_2$, $B=P_3-P_4$. For independent copies of the limits write $Z_{ij}=Z_i-Z_j$, $Y_{ij}=Y_i-Y_j$. For example at an anchor $o$ with $C_o\ne0$, $A/A(o)\to C/C_o$ uniformly in probability and
\begin{equation}\label{eq:anchor}
 \frac{B-A B(o)/A(o)}{s_N}\Rightarrow
 Y_{34}-\frac{C}{C_o}Y_{34}(o)
 -\frac{Z_{34}}{Z_{12}}\left(Y_{12}-\frac{C}{C_o}Y_{12}(o)\right).
\end{equation}
Use any fallback for zero denominator. Multiply through by $A(o)$, cancel the leading product and use $A(o)/N^\gamma\Rightarrow C_o Z_{12}$, nonzero almost surely. In the example following \eqref{eq:departure} a nonzero anchor at a distinct death gives a two-dimensional validation law with density conditional on the two driver differences, by the rank tests. The last term of \eqref{eq:anchor} accounts for estimating the slope.

\begin{theorem}[Set of observed matches]\label{th:match}
Let $T_0\subset T$ be compact and convex with $C$ taking both signs there, for example a sufficiently long off-diagonal segment as in Proposition~\ref{prop:zeros}. Fix $u_0\in\R$ and choose a deterministic tolerance $r_N$ with $\log(2N)/r_N\to0$ and $r_N/s_N\to0$. Report the closure
\[
 \mathcal A_N=\overline{\{(\theta,B(\theta)/s_N):\theta\in T_0,\
                 |A(\theta)-s_Nu_0|\le r_N\}} .
\]
With probability tending to one it is nonempty. Use a fixed singleton otherwise. Put $Z_0=\{\theta\in T_0:C_\theta=0\}$. Let $I(\theta)$ contain zero, the positive ray if $\theta\in\overline{\{C>0\}}$, and the negative ray if $\theta\in\overline{\{C<0\}}$, with closures in $T_0$ and no other values. Then in Hausdorff law
\begin{equation}\label{eq:match}
 \mathcal A_N\Rightarrow
 \left\{(\theta,Y_{34}(\theta)+Z_{34}h(\theta)):
  \theta\in Z_0,\ h(\theta)\in I(\theta)\right\},\qquad
 h(\theta)=\frac{u_0-Y_{12}(\theta)}{Z_{12}} .
\end{equation}
The maximum absolute validation coordinate converges to a finite, almost surely positive random variable. The result holds jointly for any fixed finite list of target levels.
\end{theorem}
For $u_0=0$, $r_N=\log^2(2N)$, the search uses neither marks nor a scale estimate. Reporting in normalized units requires the scale. With exact edge births and incidence it can be supplied from any one interval by Theorem~\ref{th:observe}, since the estimated exponent then equals the truth with probability tending to one.
\begin{proof}
First, almost surely $Y_{12}$ has no relative local extremum at the fixed level $u_0$ on $Z_0$. In the Gaussian cases regress locally on the value at a fixed center. The coefficient stays bounded below by a positive constant in a neighborhood by covariance continuity and nondegeneracy. Given the independent remainder, the supremum and infimum on compact subsets there increase strictly with a diffuse scalar. A countable basis of compact neighborhoods relative to $Z_0$ excludes even non-strict local extrema at $u_0$.

In the stable case fix $0<z<L$. By \eqref{eq:lens}, $J(1,z)=-C-mz$ is strictly negative uniformly on $Z_0$. By compactness a bounded patch with $w>1$ of positive $M$-measure has the same property. In the Poisson representation of the first copy take the first occupied radial band $(2^{-j-1},2^{-j}]$, $j\ge0$, on this patch. One exists almost surely by infinite total intensity. Conditional on the index, counts through it, the shape of a uniformly labeled point in that band and all remaining points, its radius has a density. It multiplies a continuous function bounded away from zero with one sign. The compensations are deterministic, and continuity of the remainder follows by subtracting that jump from the continuous version, first on a countable dense set. Conditional extrema on fixed compact subsets are again atomless.

Couple the converging continuous residual interpolants and the drivers along subsequences with almost sure convergence, including the interpolation errors divided by $r_N/s_N$, which vanish in probability by Lemma~\ref{lem:grid}. This uses ordinary weak representation on separable continuous-function spaces. One can lift the configurations conditionally given these variables since finite point configurations are standard Borel. The reported closed set is measurable since the finite entrance cells intersected with $T_0$ can be exhausted by closed inequalities with rational slack in strict constraints. The limiting graph is compact by the sign closures and continuity.

In the coupling we have $A/s_N=a_N C Z_{12,N}+Y_{12,N}$ and the analogous validation expression, with subscripts $N$ denoting prelimit differences. Since $Z_{12}\ne0$, all selected points have bounded $a_N C$. Any subsequential limit has $\theta\in Z_0$ and $a_N C\to h(\theta)\in I(\theta)$. This proves the outer inclusion and bounds validation values. For the converse, if $h(\theta)\ne0$, choose $0<\epsilon<|h(\theta)|$. In every small ball around $\theta$ one can attain $a_NC=h(\theta)\pm\epsilon$ for all sufficiently large $N$, along a segment to a point of the required sign. Take the ball small enough that the limiting training residual oscillates by less than $|Z_{12}|\epsilon/3$. The two values of the interpolated training expression then bracket $u_0$ strictly. Continuity on their joining segment gives an exact interpolated match and hence a true match within tolerance. When $h(\theta)=0$, absence of local extrema gives points of $Z_0$ arbitrarily close with training residual strictly above and below $u_0$. The same segment argument works even if the segment leaves $Z_0$. Shrink the balls and apply the outer inclusion to obtain the specified validation values. Compactness gives Hausdorff convergence. Opposite fixed signs of $C$ ensure existence by the same bracketing.

Finally select a limit threshold measurably using training alone, for instance by successive coordinate minima. Conditional on training the validation coordinate there has a density by independence and pointwise nondegeneracy. This proves the positivity assertion.
\end{proof}

\section{Changing the exponent on common marks}\label{sec:move}
We now use only ordinary loops. This is a family of graph constructions on the \emph{same} positions and original uniform marks, with $\beta\in[L,U]$ and $t$ in a fixed compact interval. For sufficiently large $n$ put
\[
 \gamma_*=\frac23,\qquad
 \gamma_t=\left(\frac32-\frac{t}{2\log n}\right)^{-1},\quad
 R=u^{-2/3},\quad r=v^{-2/3}=Rw,\quad d_t=\gamma_t/\gamma_* .
\]
Thus $R_t=R^{d_t}$. Superscript $t$ on graph quantities always means evaluation at the actual $\gamma_t$, including $m^t,C^t,G_W^t,K_W^t,S_n^t$. Unadorned $J_\beta$ and $M$ in this section and the next are critical, so $dM=(3/2)^2w^{-5/2}dw\dd z_0$. For $i=(\beta,t)$ and $0<h\le1$ define
\begin{align}
 D_t(a)&=e^{ta/3},\qquad
 k_i(a,w,z_0)=D_t(a)J_\beta(w,z_0/D_t(a)),\nonumber\\
 \CC_h(i,j)&=\int_0^h\int k_i(a,w,z_0)k_j(a,w,z_0)\dd M\dd a .
 \label{eq:cov}
\end{align}
The factor $D_t$ in this section is a spatial dilation, distinct from the boundary coefficient in \eqref{eq:profile}.

\begin{theorem}[Coupled transition]\label{th:move}
Uniformly in the functional sense of Theorem~\ref{th:main} on the parameter rectangle,
\begin{equation}\label{eq:coupled}
 \left(n^{-\gamma_t}S_n^t,\
 \frac{B_W^t(\beta)-nm^t_{\beta,\beta}-C^t_{\beta,\beta}S_n^t}{\sqrt{n\log n}}\right)
 \Rightarrow (Z_{3/2},\Ga).
\end{equation}
The first limit is the same variable throughout, independent of the centered continuous Gaussian field $\Ga$ with covariance $\CC_{1/2}$. Replacing the second numerator by $U_W^t(\beta,\beta)$ gives the same weak limit, while for the latter clipped variables
\begin{equation}\label{eq:actual}
 \frac{\Cov(U_W^t(\beta,\beta),U_W^{t'}(\beta',\beta'))}{n\log n}
 \longrightarrow \CC_1((\beta,t),(\beta',t')) .
\end{equation}
The covariance assertion holds also along convergent deterministic parameter sequences with the limiting parameters on the right. Each $\CC_h$ is positive definite on every list of distinct parameter points. The diagonal ratio of weak to actual clipped variance is $(1+e^{t/2})^{-1}$.
\end{theorem}

For comparison, Kabluchko \cite[Theorem 1.3, (13)--(14)]{K} obtains the Gaussian variance fraction $\Phi(\vartheta)$ in finite-dimensional limits for variance-normalized sums of geometric L\'evy processes under a critical growth condition. Kabluchko, Rosen and Th\"ale \cite[Theorem 2.12]{KRT} obtain a Gaussian limit of variance $1/2$ for the surface-area statistic of Poisson horospheres normalized by its standard deviation. The fixed critical graph calculation in \cite[Section 6.5]{G} separates two logarithmic ranges. Tilting their weight by $e^{ta}$ suggests the marginal fraction here. The joint calculation also changes the displacement in \eqref{eq:cov}.

\begin{proof}
In the critical coordinates the ordered intensity is $dx\,R^{-3}dR\dd M$. For $R=n^a$, $0<a<1$, we have $R_t/R\to D_t(a)$ and $w^{d_t}\to w$. At interior rescaled centers the second-center indicator tends to one. Changing the integration variable to $(y-x)/R_t$ in \eqref{eq:weights} gives displacement $z_0R/R_t$ in the new units and $K_W^t/R\to k_i$ by \eqref{eq:hold}, also for convergent parameter lists.

For $R\le n$, $R_t/R$ and its inverse are bounded, but $r$ can exceed $n$. A common H\"older envelope for $K_W^t/R$ in $(\beta,t)$ is
\begin{equation}\label{eq:movenv}
 c(1+\log w)(1+|z_0|/w^{1+\epsilon})^{1-a'},\qquad
 0<\epsilon<1/4,\quad 2<a'<3
\end{equation}
for a sufficiently small H\"older exponent and large $n$. Indeed $w^{d_t}\le w^{1+\epsilon}$, and the log derivatives of the two radii in $t$ cost $O(1+\log w)$. Interpolate as in \eqref{eq:hold} and integrate as in \eqref{eq:lensenv}. This envelope lies in $L^1(M)\cap L^2(M)$. For $R>n$ use both centers in $W$, both radii above $n$ in base coordinates, and $|K_W^t|\le cn$, giving absolute integral $O(1)$ and squared integral $O(n)$. Thus isometry and $dR/R=\log n\dd a$ give \eqref{eq:actual} for $Q_W^t$. On both sides of criticality the last assertion of Corollary~\ref{cor:q} applies to $U_W^t-Q_W^t$. Isometry gives $\sup_{\beta,t}\E|U_W^t-Q_W^t|^2=O(n)$, which transfers the covariance by Cauchy--Schwarz.

For weak convergence discard $R>\sqrt n$ by \eqref{eq:chain} in first norm at cost $O(\sqrt n)$, and use its second bound with \eqref{eq:movenv} on the rest. This gives tightness and shape truncation. On bounded shapes \eqref{eq:cum} applies unchanged, and the variance now integrates only to $a=1/2$. The bound $\E\sup_{\beta,t}|U_W^t-Q_W^t|=O(\sqrt n)$ from \eqref{eq:rect} and the uniform transfer in Section~\ref{sec:ends} prove the second-coordinate assertion for the actual graphs. Interpolation on the rectangle in $(\beta,\gamma)$ may be restricted to the moving parameters.

For the first coordinate put $y=nu$. The normalized process has law $\int_0^n y^{-\gamma_t}\dd\widehat N(y)$ with a rate-one compensated Poisson process. Its uniform distance to the critical integral is $\Op(1/\log n)$ by integrating the derivative in $\gamma$ over the shrinking interval. Use absolute first moments on $(0,1)$ and isometry on $(1,n)$, where the logarithmic factors are integrable in the respective norms. Keeping only $y\le A$ at criticality loses $O(A^{-1/6})$ in second norm for $A\ge1$. These marks have $R\ge(n/A)^{2/3}$, disjoint from the retained bounded-shape pairs for fixed $A$. Removal of the cutoffs proves independence.

Finally $\int k_i^2\dd M=e^{ta}\int J_\beta^2\dd M$ including the displacement Jacobian. Integration gives the ratio. A null contrast would vanish by continuity also at $w=1$. Choose $a\in(0,h)$ outside the finitely many crossings of the distinct functions $\beta_i e^{t_i a/3}$. Differentiating in $z_0>0$ at $w=1$ gives a contrast of profiles $f_{\beta_i,\beta_i}(z_0/(2D_{t_i}(a)))$ with distinct plateau endpoints. Proposition~\ref{prop:contact} eliminates their coefficients successively.
\end{proof}

A comparison with pure amplitude weighting is useful. Write $A_h(t)=\int_0^h e^{ta}\dd a$ in this paragraph. At a common threshold and distinct $s,t$ the correlation from $\CC_h$ satisfies
\[
 |\rho_h(s,t)|<
 \frac{A_h((s+t)/2)}{\sqrt{A_h(s)A_h(t)}}<1.
\]
Indeed the shape at each scale is $e^{ta/2}$ times the unitary dilation $J(w,z)\mapsto D_t(a)^{-1/2}J(w,z/D_t(a))$. Cauchy--Schwarz is strict at $a>0$ since a nonzero square integrable function cannot be proportional to a nontrivial unitary dilation of itself. The geometric annuli for that dilation would all have equal squared mass. A second strict Cauchy--Schwarz inequality in $a$ finishes the comparison.

\subsection{A sign change in the mixed entry}
\begin{theorem}\label{th:sign}
Let $\beta_*$ be the largest zero of $C_{\beta,\beta}$ at $\gamma_*$. Fix $1/2<h_0<1$. Take $\beta>\beta_*$ sufficiently close and put
\[
 \delta=-C_{\beta,\beta}>0,\quad L_\delta=\log(1/\delta),\quad
 T_1=L_\delta/h_0,\qquad t=3T_1 .
\]
For $i=(\beta,0)$ and $j=(\beta,t)$,
\[
 \CC_{1/2}(i,j)>0>\CC_1(i,j).
\]
There is exactly one zero in $0<h\le1$ of the mixed entry, at $h_*T_1=L_\delta+\log L_\delta+O(1)$ as $\beta\downarrow\beta_*$. These parameters are fixed before taking the graph limit.
\end{theorem}
\begin{proof}
Existence of the largest zero and negativity to its right follow from Proposition~\ref{prop:zeros}. Use only critical diagonal profiles in this proof. Set
\[
 F(q)=\int J(w,z)J(w,qz)\dd M,\qquad 0\le q\le1.
\]
It is continuous by \eqref{eq:lensenv}. Since $J(w,0)=\delta$,
\begin{equation}\label{eq:F0}
 F(0)=-\delta B_\beta,\qquad B_\beta=\frac{8\alpha^2}{\alpha-1}\int_0^\infty x f(x)\dd x\asymp1,\qquad\alpha=3/2 .
\end{equation}
Indeed in $\int J(w,z)\dd z$ substitute $v=(y-z)/w$ for fixed inner coordinate $y$. The max ball in $(y,v)$ has area $4x^2$, giving $-8w\int_0^\infty x f(x)\dd x$. Absolute convergence follows from cubic decay. At the zero $f$ changes sign once from negative to positive by the diagonal monotonicity proved in Proposition~\ref{prop:zeros}. Subtract the crossing location times $\int_0^\infty f=0$ from the first moment to see strict positivity, which persists by continuity.

We prove the uniform estimate
\begin{equation}\label{eq:q}
 c q\le F(q)-F(0)\le C q,\qquad 0<q\le1 ,
\end{equation}
in a sufficiently small right neighborhood. A fixed positive value of $f$ at a point beyond the crossing persists uniformly, so monotonicity of $f/A_\beta$ gives $f(x)\gtrsim x^{-3}$ for large $x$. On the initial negative part $g(x)-H(0)=\int_0^x(f(x)-f(s))\dd s\ge0$, and thereafter $g\ge0$. Thus by \eqref{eq:lens}, with $s=|z|/w$,
\[
 J(w,z)\le\delta,\qquad |J(w,z)|\lesssim(1+s)^{-2},\qquad
 J(w,z)\le-cs^{-2}\quad(s\ge B)
\]
for some fixed large $B$. For the last inequality use $g(x)\gtrsim x^{-2}$ at large $x$ and integrate on $w\le y\le w+1$, the rest having the same weak sign.

For small $qs$, the difference $J(w,qz)-\delta$ can be nonzero only if $w-1\lesssim qs$ by the plateau at $(w-1)\beta/2$. There its magnitude is $O(qs)$ by the uniform Lipschitz bound in $z$ from \eqref{eq:lens}. For larger $qs$ use boundedness. Integrating first in $w$ against a constant times $w^{-3/2}\dd w\dd s$ yields
\[
 |F(q)-F(0)|\lesssim\int_0^\infty(1+s)^{-2}\min(1,(qs)^2)\dd s\lesssim q .
\]
For the lower bound the adverse part of $J(w,z)[J(w,qz)-\delta]$ requires $s\le B$ and $0<J(w,z)\le\delta$, costing $O(\delta q)$ for small $q$. On $1<w<2$, $B/q<s<2B/q$ the factors are both negative with magnitudes at least $c q^2,c$, giving a positive contribution at least $c'q$. Shrink the neighborhood. For $q$ bounded away from zero use compactness and strict positivity of $F(q)$ at $\beta_*$, since both shapes are nonpositive there and negative together on a set of positive measure. This proves \eqref{eq:q}.

Consequently $A(u)=e^u[F(e^{-u})-F(0)]$ is bounded above and away from zero for $u\ge0$. Equation~\eqref{eq:cov} gives
\[
 T_1\CC_h(i,j)=\mathcal L(hT_1),\qquad
 \mathcal L(x)=\int_0^x A(u)\dd u-\delta B_\beta(e^x-1).
\]
For a fixed sufficiently large $K$, $\mathcal L'$ is positive up to $L_\delta-K$ and negative past $L_\delta+K$. In between, $\mathcal L\ge c(L_\delta-K)-O_K(1)>0$. Its unique positive zero $x_*$ is between $L_\delta+K$ and $2L_\delta$. There $\delta e^{x_*}\asymp x_*$, yielding the claimed displacement and the two signs. In particular no simplicity of the threshold zero has been assumed.
\end{proof}

\section{How many windows reveal the sign?}\label{sec:emp}
Chakrabarty and Samorodnitsky \cite[Theorems 2.1 and 2.2]{CS} distinguish soft and hard truncation for sums of truncated heavy-tailed vectors. Here the observations themselves change with $n$ and the signed contributions within a window can share vertices. On a bounded patch of shapes the expected number of ordered pairs above smaller radius $T_0$ in $m$ windows is of order $mn/T_0^2$ for $1\ll T_0\ll n$ and a patch of positive mass. This follows from \eqref{eq:intensity} by keeping $T_0\le R\le2T_0$ for the lower bound. It suggests the effective cutoff $\min(n,\sqrt{mn})$.

Use a fixed finite list of the coupled parameter settings of Section~\ref{sec:move}. In each measurement interval of length $n$ use all settings on its same marked positions. Different intervals are disjoint and separately induced. Thresholds, length, intensity and the graph rules are known. The following estimator uses one extra independent calibration interval of length $n$ with the same marked access.

For each setting divide the calibration interval into full blocks of length $l=n^{2/3}$, discarding the remainder. Average $\mathcal D/l$ on them at the actual exponent and diagonal threshold with constant caps $(a,a)$, and project the result to $[-Ca,Ca]$ with $C=1+\beta/(1-\gamma_t)$. Write $\widehat h(a)$ for this estimate, and form $\widehat G_W$ by \eqref{eq:profile}--\eqref{eq:weights} with true window ends. On measurement window $j$ use the vector with entries
\[
 P_j^{\rm cal}=B_{W_j}^t(\beta)-\sum_{z\in\Pi|_{W_j}}\widehat G_{W_j}(z).
\]
Thus calibration uses induced complexes and artificial links, without supplied population densities. In the following display let $P_j$ denote this vector or the oracle vector of clipped $U_{W_j}$, and $\bar P_m=m^{-1}\sum_{j\le m}P_j$.

\begin{theorem}[Replication and energy cutoffs]\label{th:emp}
For deterministic $m=m_n\to\infty$, $\log m/\log n\to\kappa\in[0,\infty]$, we have
\begin{equation}\label{eq:emp}
 \frac1{mn\log n}\sum_{j=1}^m(P_j-\bar P_m)(P_j-\bar P_m)^{\mathsf T}
 \ \longrightarrow_{\PP}\ \CC_{h_\kappa},\qquad
 h_\kappa=\min(1,(1+\kappa)/2).
\end{equation}
This holds jointly for any fixed finite list of deterministic schedules, including nested samples. With $n$ measurement windows, for integer $n$, put $X_j=(P_j-\bar P_n)/\sqrt{n\log n}$. For every fixed $A<\infty$,
\begin{equation}\label{eq:win}
 \sup_{0\le a\le1,\ |v|\le A}
 \left|\frac1n\sum_{j=1}^n\big((v^{\mathsf T}X_j)^2\wedge n^a\log n\big)
       -v^{\mathsf T}\CC_{(1+a)/2}v\right|\ \longrightarrow_{\PP}0 .
\end{equation}
\end{theorem}
In particular Theorem~\ref{th:sign} gives opposite empirical signs at $m=\lceil\log n\rceil$ and $m=n$ with probability tending to one. These signs concern the empirically centered clipped or calibrated readings, and Proposition~\ref{prop:degree} also gives them for the degree correction. At nonzero response, $B_W^t-nm^t_{\beta,\beta}-C^t_{\beta,\beta}S_n^t$ has infinite variance. Its one-window convergence in \eqref{eq:coupled} is insufficient for the empirical second moments in \eqref{eq:emp}. The total marked length for the larger calibrated experiment is $n(n+1)$. Uniformity in \eqref{eq:win} allows choosing an energy cutoff on this fixed sample. The proof of \eqref{eq:emp} uses deterministic schedules, and Theorem~\ref{th:extreme} describes the deviations over running prefixes on an interior log-time range.

\begin{proof}
The link vertex and edge counts bound the diagonal cone change, so the projection interval contains its mean density. The bias before projection is $O(l^{-p_t})$, where $p_t=1/\gamma_t-1$. The variance of a single block's unnormalized change is $O(l^{2-p_t})$. In fact insertion affects at most the incident edges and triangles up to constant factors plus one, since a new cone triangle uses an incident base edge. Apply \eqref{eq:mart} to this polynomially bounded functional and use conditional Jensen and the insertion bound to obtain $C l\int_0^1\min(l,u^{-\gamma_t})^2\dd u$. Block independence and projection now give at each deterministic $a$
\[
 \|\widehat h(a)-h_{\beta,\beta}^t(a,a)\|_{L^2}\lesssim\min(n^{-1/3},a).
\]
For the integrated kernel this implies
\begin{equation}\label{eq:cal}
 \E\int_W |\widehat G_W-G_W|^2\dd\Lambda=O(n).
\end{equation}
To see this put $\epsilon=n^{-1/3}$. Minkowski at a deterministic center and actual radius $R_t$ gives
$\|\widehat G_W-G_W\|_{L^2}\lesssim\min(n\epsilon,R_t\epsilon^{\gamma_t})$.
For the first bound integrate on the window. For the second integrate on the full line, splitting at the distance where the cap equals $\epsilon$. These bounds meet at $r_0=n\epsilon^{1-\gamma_t}$. Thus with $\alpha_t=1/\gamma_t$ the left side of \eqref{eq:cal} is bounded by
\[
 Cn\{\epsilon^{2\gamma_t} r_0^{2-\alpha_t}
          +n^2\epsilon^2r_0^{-\alpha_t}\}=O(n).
\]
Indeed the exponent shifts of order $1/\log n$ cost bounded factors in these powers of $n$. This calculation only needs pointwise second moments over calibration, even though the fitted profile is used at every cap.

Conditional on calibration, $P_j^{\rm cal}-U_{W_j}$ is the common shift $\E B_{W_j}-\int_{W_j}\widehat G_{W_j}\dd\Lambda$ plus the centered first integral $\int_{W_j}(G_{W_j}-\widehat G_{W_j})\dd\hp$. The expected conditional second moment of that integral is $O(n)$ by independence and \eqref{eq:cal}. Also $\E|U_{W_j}-Q_{W_j}|^2=O(n)$ per coordinate. Empirical centering removes the common shift and contracts Euclidean norm. The normalized empirical mean square of the remaining error is thus $\op(1)$. It suffices to analyze $Q$ and then apply Cauchy--Schwarz.

Fix a scalar contrast $Q_j$ of the pair integrals. Introduce independent standard normals $g_j$ independent of the windows. Conditional on the windows,
\[
 \frac{\sum_{j\le m}g_jQ_j}{\sqrt{mn\log n}}
 \quad\text{is centered normal with variance}\quad
 A_n=\frac{\sum_{j\le m} Q_j^2}{mn\log n}.
\]
Trim at smaller base radius $T_0=\min(n,\sqrt{mn})$. If $m\le n$, the expected absolute discarded contribution after normalization is $O(m(n/T_0+1)/\sqrt{mn\log n})=o(1)$ by \eqref{eq:movenv}. If $m>n$ use the $O(n)$ tail variance per window and independence. Restrict to bounded shapes, with vanishing squared error as the bound grows by isometry.

Now condition on the normals. The normalized second cumulant tends to the retained quadratic form of $\CC_{h_\kappa}$ since $m^{-1}\sum g_j^2\to1$ and $\log T_0/\log n\to h_\kappa$. For $j>2$, \eqref{eq:cum} bounds the absolute normalized cumulant of order $j$ by
\[
 \frac{C_{j,B} nT_0^{j-2}\sum_{i\le m}|g_i|^j}{(mn\log n)^{j/2}}\ \longrightarrow\ 0
\]
almost surely using one infinite sequence of multipliers and $T_0^2\le mn$. Conditional moments therefore give a normal limit. Remove the shape cutoff. The unconditional characteristic function is $\E\exp(-t^2A_n/2)$, so uniqueness and convergence of Laplace transforms give convergence in probability of $A_n$ to the deterministic quadratic form. The normalized squared empirical mean costs $O(1/m)$ in expectation by the full variance bound. Polarization proves \eqref{eq:emp}.

For \eqref{eq:win} first use the uncentered oracle energies $Y_j=Q_j^2/(n\log n)$, with $\E Y_j=O(1)$. For $a<1$ the average of $Y_j\wedge b_n$, $b_n=n^a\log n$, over $n$ windows has variance $O(b_n/n)=o(1)$. To bound its mean above use $\lfloor n^{a+\epsilon}\rfloor$ windows for $0<\epsilon<1-a$. Their capped average concentrates about the same mean and is at most their uncapped average. The preceding result and $\epsilon\downarrow0$ give the upper bound. For the lower bound use $\lfloor n^a\rfloor$ windows if $a>0$ and $\lfloor\sqrt{\log n}\rfloor$ if $a=0$. The chance of even one cap being active tends to zero by Markov and a union bound. Convergence in probability and nonnegativity bound the liminf of the mean from below. At $a=1$ the same no-cap argument gives convergence on all $n$ windows. Monotonicity and continuity of the limit give uniform convergence in $a$ by finite partitions. The inequality
\[
 |(x^2\wedge b)-(y^2\wedge b)|\le |x-y|(|x|+|y|)
\]
and empirical Cauchy--Schwarz allow the preceding perturbations uniformly in $a$, including empirical centering. The tight empirical trace and a finite net extend the result to all indicated contrasts.
\end{proof}

Polarize the capped energies at sums and differences to estimate the mixed curve. Although the capped functional need not itself be quadratic, the limiting one is. The first zero of the continuous polarized estimator in Theorem~\ref{th:sign} converges in probability to $2h_*-1$, with any fallback if absent, by uniform convergence and the unique strict sign change.

One can also allow selection of the two parameter points on a compact rectangle at a higher observation cost. Use a mesh of size $1/n$ and $O(n^2)$ nodes. For any prescribed node pair the probability of error exceeding a fixed $\epsilon>0$ anywhere in $a$ tends to zero uniformly in the pair. Otherwise extract a convergent pair subsequence. All the estimates just proved hold along it by the convergent-list version of Theorem~\ref{th:move}, with the target curves converging uniformly by \eqref{eq:movenv}. Now use $\lceil100\log n\rceil$ independent groups, each with its own calibration and $n$ measurement intervals for all nodes. Take pointwise medians and interpolate over the two parameter points. For each pair the probability that at least half the groups fail is at most $\exp(-\lceil100\log n\rceil/8)$ eventually by the bounded-variable exponential inequality at failure probability below $1/4$. A union bound over $O(n^4)$ pairs and uniform continuity give simultaneous consistency at total marked length $O(n^2\log n)$. This gives absolute accuracy. Determining a sign by this guarantee requires separation from zero.

\section{Recovering the fluctuation of the observed graph}\label{sec:obs}
Return to one fixed, possibly unknown, $\gamma$. The observer knows the hard rule, unit intensity, unwrapped length $n$, threshold units and coefficient field. A bounded unmarked record means all vertices including isolates, the graph at the left endpoint of $[L,U]$ and every edge arrival through $U$, up to one common vertex permutation. There are no positions, marks or subwindow labels. A record through a ceiling $H\ge U$ can include all graphs from zero through $H$. The target is the actual field $Y_n$ in \eqref{eq:two} on the same sample. The leading driver and the law of a simulated field are different targets.

\begin{theorem}[Observation boundary]\label{th:observe}
For each fixed $1/2<\gamma<1$ exact births in any fixed open subinterval of $(L,U)$ together with the vertex list and a fixed positive edge-density snapshot identify $\gamma$ exactly with probability tending to one. In the bounded unmarked record one can estimate $Z_n$ to $\op(1)$. For $\gamma\ge2/3$ one can also estimate $Y_n$ to $\op(1)$ in uniform norm.

For $1/2<\gamma<2/3$, even access to all graphs through any fixed ceiling, the true parameters and the positions cannot give $\op(1)$ error at any fixed pair with $C\ne0$. More precisely, for a signed test measure $\lambda_n$ of total variation at most one chosen measurably from the bounded record, recovery of $\int Y_n\dd\lambda_n$ to $\op(1)$ is possible exactly when $\int C\dd\lambda_n\to0$ in probability. This includes a selected single query.

One additional unmarked count of edges at a prespecified deterministic $T_n\to\infty$ with $T_n\le\log n$ suffices for uniform recovery for every fixed $\gamma$. Consequently in the lower Gaussian regime, if $C$ is nonzero somewhere on $T$, observation of the whole filtration through deterministic ceilings $H_n\ge U$ permits uniform recovery exactly when $H_n\to\infty$.
\end{theorem}

\subsection{A count with its vertex correction}\label{sec:count}
Write $N=\Pi(W)$, $E(t)$ for the number of unordered edges at $t$, $\mu=1/(1-\gamma)$ and $A_\gamma=\mu-1/\gamma$. At the true parameter set
\begin{equation}\label{eq:Star}
 S^*(t)=\gamma\{E(t)/t-n\mu-A_\gamma(N-n)\}.
\end{equation}
The older and younger full-line integrated degrees at $(x,u)$ are $o=t\mu$ and $q=t(R-1)/\gamma$ by integration of \eqref{eq:rule}. Denote their window versions by $o_W,q_W$. Expanding the ordered edge count into its compensated integrals, as in the order-two case of \cite[Lemma 3.5]{RS}, gives
\[
 E(t)=\int_W q_W\dd\Lambda +\int_W(o_W+q_W)\dd\hp+M_t,\qquad
 \E M_t^2=\E E(t)\le nt\mu ,
\]
where $M_t$ is the ordered double integral of the edge indicator. Indeed the two one-point terms come from fixing each endpoint in turn, and isometry gives the displayed variance. Since $\int_W q\dd\Lambda=nt\mu$, collecting terms gives exactly
\begin{equation}\label{eq:edges}
 \frac{S^*(t)-S_n}{\gamma}=\frac{M_t}t-O_t-L_t,\qquad
 O_t=\frac1t\int_W(o-o_W)\dd\hp,\qquad
 L_t=\frac1t\int_W(q-q_W)\dd\Pi .
\end{equation}
The younger loss is raw. For $0<t\le n$,
\begin{equation}\label{eq:loss}
 \E O_t^2\lesssim t^p n^{1-p},\qquad
 \E L_t^p\lesssim t\log^2(2+n/t).
\end{equation}
For the first bound one factor of $(o-o_W)/t$ is bounded. The total missing older mass is $O(t^2(n/t)^{1-p})$ by scaling the two positions in \eqref{eq:cut}. At distance $d$ from an end the missing younger contribution divided by $t$ is at most $cR(1+d/(tR))^{-1/p}$ by integrating the cap. Subadditivity at power $p$ and integration in position and mark give $ct\int_1^\infty R^{-1}\log(1+n/(tR))\dd R$, proving the second bound.

For fixed $t>0$, $S^*(t)-S_n=\Op(\sqrt n)$, so $E(t)/n=t\mu+\Op(n^{\gamma-1})$. For $t=T_n$ as in Theorem~\ref{th:observe}, \eqref{eq:edges} gives $\op(\sqrt n)$ error. Omitting the vertex correction then adds $\gamma A_\gamma(N-n)$, with a nondegenerate normal limit after division by $\sqrt n$. Conversely an isolated threshold $t\ge2n$ yields a complete graph and gives no new information. A growing ceiling allows a choice of $T_n=\min(H_n,\log n)$.

\subsection{Recovering the parameter from incidence and births}\label{sec:id}
Use half the edge arrival time, equal to $|x_i-x_j|u_i^\gamma u_j^{1-\gamma}$ for $u_i\le u_j$. In a complete bipartite incidence pattern take three middle vertices against four anchors. Guess two anchors older than all three and two younger, and guess the signs of the twelve displacements. Only the cross births need be visible. In each signed two-by-three array take absolute two-column determinants $A_{ij},D_{ij}$, from older and younger rows respectively. At the true ordering with signs of $x_{\rm middle}-x_{\rm anchor}$, determinant expansion gives
\[
 A_{ij}=c |x_i-x_j|(u_i u_j)^{1-\gamma},\qquad
 D_{ij}=c' |x_i-x_j|(u_i u_j)^\gamma,
\]
where each constant is the distance between its anchors times the corresponding product of mark powers. Hence among the sign choices there is an equation
\begin{equation}\label{eq:guess}
 F(z)=\sum_{e\in\{12,13,23\}}\epsilon_e A_e(A_e/D_e)^z=0,\qquad
 z=\frac{1-\gamma}{2\gamma-1}>0,\quad \gamma=\frac{1+z}{1+2z}.
\end{equation}
Indeed the powers cancel to leave the signed additivity of three distances on a line. Discard zero determinants and identities. After combining equal bases a nonzero sum has at most two real roots counting multiplicity, by dividing out one exponential and applying Rolle's theorem to the remaining derivative. At a true guess the bases are distinct almost surely and the root is simple. After removal of common factors the derivative is a linear combination of successive position gaps with coefficients proportional to differences of log marks, nontrivial almost surely. Even for wrong guesses signed minors are almost surely nonzero, since conditional on marks their two products have different pairs of linear factors in positions on each ordering cell. Insertion extends the null statements to all finite patterns. An equation alone can be ambiguous. For positions $0,1,3$, marks $0.2,0.4,0.8$ and $\gamma=3/4$, the true signed equation reduces up to a positive factor to $2-3y+y^2=0$, $y=2^{(z-1/2)/2}$, with positive roots in $z$ at $1/2,5/2$.

Choose an inner open band with closure inside the observed birth band. Give the vertices independent continuous priorities. At each of the first $\lceil\log(2+n)\rceil$ roots in priority order, or all if fewer, enumerate all guesses with this root a middle vertex and all cross births inside the inner band. Keep candidates within $1/\log(2+n)$ of $\gamma_0=1-nt/E(t)$ using the exact fixed snapshot. Return any measurably ordered candidate from the first root passing this screen. Use a fixed admissible fallback on failure, including an undefined pilot. Section~\ref{sec:count} gives $\gamma_0-\gamma=\Op(n^{\gamma-1})$.

Genuine roots have positive density with high probability. Put three middle marks close to an interior mark, and two anchors just older and two just younger. Cluster the middle positions and put all anchors near another location chosen to put cross times strictly in the inner band. Seven disjoint boxes enforce this in a fixed tile without exterior exclusions. Independent tiles and $N/n\to1$ give the assertion. Thus the first genuine priority index is tight.

For a fixed number $K$ of roots it suffices to consider finite random lists. Under insertion of a typical point on the full line the two-step neighborhood at $U$ is finite almost surely, since the degree given each positive mark has finite mean and insertion ensures all neighbors have finite degree almost surely. Every possible pattern at the root is in this neighborhood. Almost surely the finite list has no incorrect value within twice the shrinking pilot tolerance eventually. A restriction to the interval only removes guesses. More explicitly, for an averaged full-line insertion failure probability $p_n$, the probability of seeing any such failure in the first $K$ is at most $\PP(N<n/2)+2Kp_n$ by insertion and uniform priorities. Dominated convergence makes $p_n\to0$. First fix $K$ and then increase it, keeping the global pilot event separate. This proves exact recovery. No bound on the expected number of guesses over the entire graph is required.

\subsection{The hidden sum and the cost of a sensor message}
Fix a finite ceiling $H$. Tag marks in a fixed interval $[a,b_*]\Subset(0,1)$. Reveal the positions, tags and untagged marks. Set every tagged mark provisionally to $a$ and protect the tagged points having no possible neighbor at $H$ in this configuration. The radius is nonincreasing in each mark even through a change of their order. Reveal the other tagged marks. Since protection used none of the numerical tagged values, the protected marks remain independent uniforms on $[a,b_*]$ conditional on this information and the entire graph filtration through $H$. In particular it would be inappropriate to decide protection from the actual isolate list alone.

With probability tending to one at least $\kappa n$ points are protected for some $\kappa>0$. The potential-neighbor region of a tagged inserted point has finite intensity by integrability of $s^{-\gamma}$ at zero. Its void probability on the line is positive. Truncating the check to a fixed distance gives finite-range dependent unit-tile counts of bounded second moment, whose average therefore converges in probability to its mean. The expected discrepancy per length from the full-line check tends to zero as the distance grows by that same integrability. Restricting to the window can only increase protection.

Given this oracle the unresolved part of $S_n$ is a sum of $k$ independent copies of $V^{-\gamma}$ for $V$ uniform on $[a,b_*]$. Their sum has density bounded by $C/\sqrt k$ for $k\ge2$. Indeed the one-copy density is proportional to $x^{-1-1/\gamma}$ on a nontrivial compact interval. Its characteristic function $\phi$ is $O(1/|t|)$ by integration by parts, strictly less than one in modulus off zero and bounded in modulus by $e^{-ct^2}$ near zero by positive variance. Integrate $|\phi|^k$ near zero and bound the rest by $\|\phi\|_2^2\sup_{|t|\ge\epsilon}|\phi(t)|^{k-2}$. Fourier inversion gives the bound.

Even allowing a sensor access to all marks, if the entire extra transcript has at most $M$ possible values given the baseline and independent randomness, every decoder satisfies
\begin{equation}\label{eq:menu}
 \PP(|\widehat S-S_n|\le r)\le\PP(k<\kappa n)+C M r/\sqrt n .
\end{equation}
Condition also on the randomization. There are at most $M$ possible centers and success requires membership in the union of their radius-$r$ intervals. This includes adaptive choices conveyed to the decoder as part of the message.

\begin{proof}[Completion of Theorem~\ref{th:observe}]
At the exactly identified parameter all densities are deterministic model functions. Use \eqref{eq:Star} at a fixed observed threshold. The $\Op(\sqrt n)$ error is $\op(n^\gamma)$ and, for $\gamma\ge2/3$, $\op(s_n)$. Exact identification with probability tending to one permits using the estimated exponent even in the scale. For $\gamma<2/3$ the error after integrating the normalized surface is $\Op(1)$ times $\int C\dd\lambda_n$, proving sufficiency. If the absolute coefficient exceeds a fixed $\eta>0$ with probability bounded below along a subsequence, on that event invert the linear expression for $\int Y_n\dd\lambda_n$ to recover $S_n$ from any proposed estimate. The conditional density bound with $M=1$ makes success at tolerance $\epsilon\sqrt n/\eta$ on the event have probability at most $o(1)+C\epsilon/\eta$. Take $\epsilon$ small. This precludes consistency, even for nonlinear predictors with the extra oracle information. The extra count achieves the required accuracy by \eqref{eq:loss}. A bounded subsequence of ceilings gives the same obstruction, proving necessity.
\end{proof}

\begin{cor}[Additional information in bits]\label{cor:bits}
Let $1/2<\gamma<2/3$ and suppose the baseline is the exact filtration through fixed $H\ge U$. For $1\le M=M_n\le n^{1/10}$ the optimal error order in probability with an additional transcript taking at most $M$ values is $\sqrt n/M$ for $S_n$, and $1/M$ in uniform norm for $Y_n$ if $C$ is nonzero somewhere. The bounds are attainable and have matching lower bounds at every fixed success probability in $(0,1)$. For arbitrary budgets, consistency for that $Y_n$ is possible exactly when the number of available additional bits tends to infinity.
\end{cor}
\begin{proof}
Use \eqref{eq:menu} with $r=\epsilon\sqrt n/M$ and invert at a nonzero coordinate for the field. For the upper bound take the prespecified extra threshold $T_2=(1+H)M^2$. By \eqref{eq:edges}--\eqref{eq:loss} the quadratic term after division has variance $O(n/M^2)$. At error scale $\sqrt n/M$ the older variance and younger $p$th moment in those units are respectively
\[
 O(M^{2+2p}/n^p),\qquad O(M^{2+p}\log^2(2+n)/n^{p/2}),
\]
both vanishing for $p>1/2$ in the stated range. Thus $S^*(T_2)-S_n=\Op(\sqrt n/M)$. At a baseline threshold $t>0$ the sensor needs only the tight scalar
\[
 D'=\frac{E(T_2)/T_2-E(t)/t}{\sqrt n}
     =\frac{S^*(T_2)-S^*(t)}{\gamma\sqrt n}.
\]
Send the bin of $\arctan D'$ among $M$ equal bins of $(-\pi/2,\pi/2)$. The tangent of its midpoint differs from $D'$ by $\Op(1/M)$ by tightness and local Lipschitz continuity, also for bounded $M$ by tightness. Add $\gamma\sqrt n$ times the decoded value to $S^*(t)$ using the identified parameter. This proves the upper bounds. For any diverging bit budget use a slower diverging alphabet within the range. A bounded subsequence is excluded by \eqref{eq:menu}.
\end{proof}
The cost concerns the extra message only. The baseline graph is already available. No mean-square optimality or transition at the exponent $1/10$ is implied.

\subsection{Finite precision and model calibration}\label{sec:precision}
The next bounds specify sufficient precision. Suppose the record includes an exact fixed density snapshot and coherent incidence with each birth time measured to error at most $\delta_n\downarrow0$. For the full surface assume each reported graph is the flag graph of its reported edges, nested and between the true graphs at $\beta-\delta_n$ and $\beta+\delta_n$, also at endpoints. An extra count, when used, is exact.

In \eqref{eq:guess} take screen width $1/\log(2+n)+\sqrt{\delta_n}$ and keep only roots with $|F'|>\delta_n^{1/4}$, using the exact branch at zero error. On a fixed full-line two-step neighborhood, enlarged slightly in threshold if necessary, membership in the interior band stabilizes almost surely. All nonzero determinants have a positive random margin. On a compact neighborhood of the true $z$, the finite set of equations changes in $C^1$ by $O(\delta_n)$ with a random constant. The pilot confines accepted values there. A true simple root persists within $O(\delta_n)$ and any simple root at the true value behaves likewise. Functions nonzero at the true value are eventually excluded. At a multiple root of order $k$ a perturbed root nearby is at distance $O(\delta_n^{1/k})$ and has derivative $O(\delta_n^{(k-1)/k})$ by Taylor's theorem. Identities have perturbed derivative $O(\delta_n)$. The derivative screen excludes both. Applying the same fixed-$K$ argument as in Section~\ref{sec:id} proves $\widehat\gamma-\gamma=\Op(\delta_n)$ pointwise in the true exponent.

We claim that $\delta_n=o(n^{-1/2})$ suffices to retain the positive recovery statements for $Y_n$. To control the ranks, take a threshold net of spacing $1/n$ and enlarge each band to include its cell and timing errors. There are $O(n)$ bands of widths $O(\delta_n+1/n)$. Reveal points by increasing mark. The number of edges entering a band equals $\int F\dd\Pi$ where $F$ counts older neighbors of the arriving point in the difference shell. With high probability all older degrees in the largest graph are at most $b_n=c\log(2+n)$ by insertion and the Poisson tail. Use the predictable truncation $J=F\wedge b_n$. Its compensator is bounded simultaneously by
\[
 \int J\dd\Lambda\lesssim(\delta_n+1/n)\sum_{v\in\Pi|_W}v^{-\gamma}
       =\Op(n\delta_n+1),
\]
where $v$ denotes the mark. Indeed for each older point integrate the younger shell on the line using the full younger mean. For bounded nonnegative predictable $J$,
\[
 \PP\left(\int J\dd\Pi>(e-1)\int J\dd\Lambda+b_n x\right)\le e^{-x}.
\]
This follows by successive conditioning for simple predictable integrands from the Poisson exponential formula and $e^{J/b_n}-1\le(e-1)J/b_n$, then bounded approximation and Fatou's lemma. A union bound with $x=4\log(2+n)$ bounds every band count by $\Op(n\delta_n+\log^2(2+n))$. For each query compare through its lower graph and change disputed edges one by one, applying Lemma~\ref{lem:edge} at birth and death separately. The same uniform error bound holds for the ranks and is $\op(\sqrt n)$.

On any compact exponent neighborhood with minimum $\gamma_->1/2$, $m$ is Lipschitz and $C$ is H\"older of order $\gamma_-$ by integrating $\min(\Delta,(1+|t|)^{-1/(1-\gamma_-)})$ in \eqref{eq:hold}. A finite-length approximation to $C$ using the length-$l$ density has error $O(l^{-p\gamma})=O(l^{-(1-\gamma)})$ by the same calculation with $l^{-p}$. For instance use $l=\lceil n^{2/(1-\widehat\gamma)}\rceil$ at an admissible estimate and evaluate the model integrals to accuracy $n^{-2}$ at the mesh nodes. These are deterministic Poisson integrals. Spatial tails can be truncated using \eqref{eq:hold}, counts by polynomially weighted Poisson tails, and finite integrals by ordinary quadrature since the tie sets have measure zero. A threshold mesh $n^{-3}$ adds errors of order $n^{-3}$ for $m$ and $n^{-3\gamma_-}$ for $C$, which suffice at the recovery scales. Mesh $n^{-4}$ suffices for $O(n^{-2})$ uniform accuracy at the fitted parameter.

The errors in $m,C$ are then $\op(s_n/n),\op(s_n/n^\gamma)$ respectively, since $\gamma-\max(1/2,1/\nu)\le1/6<\gamma_-/2$. The plug-in change of \eqref{eq:Star} is $\Op(n\delta_n)$ by $E(t)/t=\Op(n)$ even at the designed extra threshold. For the scale, classify as critical when $|\widehat\gamma-2/3|\le1/\log^2(2+n)$ and otherwise use the formula at the estimate. The ratio to $s_n$ tends to one at each fixed $\gamma$. Tightness of $Y_n$ gives the positive recovery statements, including sufficiency of $\int C\dd\lambda_n\to0$ in probability for contrasts of bounded total variation chosen from the reported record in the lower Gaussian regime.

For necessity of that cancellation condition, assume the bounded reports, including the snapshot, are generated solely from the exact filtration through some fixed finite ceiling and randomization independent of the point process. Condition on the randomization in the proof of \eqref{eq:menu}. The reported record and the selected contrast are then determined by the enlarged oracle, so the same obstruction applies with $M=1$. This hypothesis concerns the information available to the reporting rule. Timing accuracy and nesting alone leave the rule free to depend on hidden data. The timing mesh above is a sufficient precision condition.

Finally, with exact births, any prespecified real-valued measurable statistic of the bounded record, including its selection rule, can be calibrated by independent model simulation at the identified parameter. Use a prespecified number of simulations, possibly growing with $n$. Apply the same statistic and randomization law to each record, using independent continuous labels to break ties. At the true parameter the rank of the observation among the observed and simulated values is uniform by exchangeability, as in \cite[Lemma 3.1 and the tie-breaking discussion]{Myl}. Couple simulations by the same random seeds. The total variation error of the unconditional rank law is at most $\PP(\widehat\gamma\ne\gamma)$.

\subsection{A simultaneous band from separately induced curves}\label{sec:band}
Here the data consist only of the ordinary loop curve $B(\beta)$ on $[L,U]$ and one edge count $E(t)$ at fixed $t>0$ on each of several separately induced windows. The interval memberships must be supplied. One can localize all diagonal cancellations without exact parameter recovery or population integration. Write $c(\beta)=C_{\beta,\beta}$, $c_E=t/\gamma$ and $b_n=s_n/n^\gamma$. For two windows of length $n$ put
\[
 \widehat\gamma=1-\frac{2nt}{E_1(t)+E_0(t)},\qquad
 \widehat c_n=\frac{t}{\widehat\gamma}
              \frac{B_1-B_0}{E_1(t)-E_0(t)}.
\]
Return the zero curve on undefined divisions or inadmissible estimates. We have
\begin{equation}\label{eq:band}
 \frac{\widehat c_n-c}{b_n}\Rightarrow
 W=\frac{Y_1-Y_0-(c/c_E)(Y_1^E-Y_0^E)}{Z_1-Z_0}
\end{equation}
on the diagonal. The subscripts indicate independent copies. Here $Y^E$ is the limit of $(E(t)-nt\mu-c_E S_n)/s_n$. It vanishes for $\gamma\ge2/3$ and is jointly Gaussian with $Y$ otherwise. In either case the first driver is independent of the residuals.

Indeed \eqref{eq:edges}--\eqref{eq:loss} reduce this edge numerator to $M_t+t A_\gamma(N-n)+\op(\sqrt n)$, in agreement with \cite[Section 7.3]{G}. For $p>1/2$ append the two centered terms to the spatial block proof. The count is additive and the double-integral split error has variance at most $Cl^{1-p}$ by ordered isometry and \eqref{eq:cut} for edges across the cut. Hence the scalar errors are summable after normalization on dyadic lengths, the fixed-block vector central limit theorem applies, and the bounded-radius approximation gives the same independence. The pilot error $\Op(n^{\gamma-1})$ is $\op(b_n)$ since $2\gamma-1<\max(1/2,1/\nu)$. The edge difference divided by $n^\gamma$ tends in law to $c_E(Z_1-Z_0)$, nonzero almost surely. Subtract $c/c_E$ from the ratio before multiplying by the fitted constant to obtain \eqref{eq:band}.

The norm of $W$ is atomless. Its numerator has positive norm almost surely by taking a nonzero contrast of two distinct thresholds annihilating $c$, using the rank tests of Theorem~\ref{th:main}. The denominator is independent and diffuse. For fixed integers $1\le k\le m$, take $m+1$ disjoint window pairs at length $n$, with pair zero reserved for reporting, and another disjoint reference pair at length $N'=n\lceil\log n\rceil$. Use as half-width the $k$th smallest of
\[
 \|\widehat c_n^{(j)}-\widehat c_{N'}^{\rm ref}\|,\qquad 1\le j\le m .
\]
The band about $\widehat c_n^{(0)}$ covers $c$ simultaneously with probability tending to $k/(m+1)$. Indeed $b_{N'}/b_n\to0$, so the common reference perturbs the scaled calibration distances by $\op(1)$. The scaled true errors have independent identically distributed continuous norm limits, giving uniform rank for the reporting error. For example $m=k=19$ gives limiting coverage $0.95$. On coverage the set where the band includes zero contains every diagonal cancellation in the interval, and all reported signs outside it are correct, even after selection. Inclusion alone does not certify existence of a zero.

\appendix
\section{A degree-based correction for the covariance experiment}\label{app:degrees}
We return to Section~\ref{sec:emp}, with known parameters and a fixed finite list. We give a second measurement design for that experiment. The graph generator must still run the settings on common positions and marks in each window. The analyst receives the loop count $B$ and unordered edge count $E_W$ at each target $\beta$, and for vertices of target degree at least $N_0=n^{2/3}$, their degrees at
\[
 \beta,\ \beta/2,\ \beta/3,\ \beta/4,\ \beta/5,\ \beta/6
\]
on the same vertices at the same $\gamma_t$. A multiset of these vectors suffices. Window memberships are required, but matching vertices across exponents is unnecessary. The correction below works with deterministic model integrals and no observed marks.

\subsection{Inverting the needed integral}
For one setting put $\lambda=\beta/2,\ q=1/(1-\gamma_t)$, $r=\lambda u^{-\gamma_t}$ and let $x$ be the shorter distance to an end. For a Lipschitz function $g$ with $g(0)=0$ write
\[
 A_r(d)=1\wedge(r/d)^q,\qquad
 G_g(x,r)=\left(\int_0^x+\int_0^{n-x}\right)g(A_r(d))\dd d,
 \qquad F_b(x,r)=G_{\rm id}(x,br).
\]
In this appendix $b$ ranges over the six reciprocal multipliers. Both states below have $0\le x,y\le n/2$ and positive radii. We claim
\begin{equation}\label{eq:inverse}
 |G_g(x,r)-G_g(y,s)|\le C\,\mathrm{Lip}(g)
 \max_b |F_b(x,r)-F_b(y,s)|.
\end{equation}
Normalize the Lipschitz constant to one and denote the maximum by $e$. If one target cap is identically one, comparison with $ng(1)$ costs at most $n-F_1$ of the other, at most $e$. Otherwise both far sides are unsaturated at every multiplier. Let $c=q/(q-1)$, $d_0=1/(q-1)$ and $L(x)=x^{1-q}+(n-x)^{1-q}$. Direct integration gives
\[
 F_b(x,r)=
 \begin{cases}
 2cbr-d_0 b^q r^q L(x),&x\ge br,\\
 x+cbr-d_0 b^q r^q(n-x)^{1-q},&x<br .
 \end{cases}
\]
Call these cases long and short. As the multiplier increases there are first both-long states, then mixed states in one orientation, then both-short states, with empty groups allowed. Hence there are at least two both long, three mixed or three both short. Any three distinct scales separate $1,b,b^q$ by strict convexity, and any two separate $b,b^q$. The inverses are uniformly bounded for $q$ in a small compact neighborhood of three.

With three both short, $|x-y|+|r-s|\lesssim e$. Changing the center costs at most $2|x-y|$ and changing the radius costs $2c|r-s|$ by monotone comparison of the full-line caps. With two both long,
\[
 |r-s|+|r^qL(x)-s^qL(y)|\lesssim e .
\]
Since $x\ge r/6,\ y\ge s/6$, replacing both radii by $v=\min(r,s)$ costs $O(e)$ also in the tail coefficients. At common radius the absolute center derivative is bounded by $v^q(x^{-q}-(n-x)^{-q})$ by contraction of the cap at one. Integration costs at most $v^q|L(x)-L(y)|/(q-1)$. Finally in three mixed cases, say $x$ short, coefficient separation gives $x+|r-2s|\lesssim e$. Replace $x$ by zero at cost $O(e)$. Folding the interval gives exactly the same integrals at $(0,r)$ and $(n/2,r/2)$, for every multiplier and function. The latter state is long at every multiplier since $r<n-x\le n$. Now use two both-long comparisons from the mixed group. This proves \eqref{eq:inverse} even when the states themselves cannot be identified.

\subsection{Correction and error}
Let $D_b$ be the six degrees and $D=D_1$. Fix a measurable fit using only these degrees, independent of calibration, minimizing $\max_b|D_b-F_b(\hat x,\hat r)|$ to within one on
$[0,n/2]\times[\lambda,6n]$, for example the first qualifying point of a countable dense set. Capping the true $r$ at $6n$ preserves all six integrals. Let $g(a)=h^t_{\beta,\beta}(a,a)$ and $a_0=C^t_{\beta,\beta}/(\beta/\gamma_t)$. The denominator is the full-line integral of the unit-radius edge profile $A_\beta$ of \eqref{eq:profile}. Define
\begin{equation}\label{eq:deg}
 P^{\rm deg}=B-a_0 E_W-
     \sum_{D\ge N_0}\big\{G_g(\hat x,\hat r)-a_0D\big\}.
\end{equation}
One may use the deterministic length-$n^4$ model mean per length in place of $g$, including in $a_0$. Indeed its uniform error is $O(n^{-4p_t})$ and its integrated full-line error is $O(n^{-4(1-\gamma_t)})$ as in Section~\ref{sec:precision}. The error in each fitted integral is at most $O(n^{1-4p_t})$. Since the total count has second norm $O(n)$ and the total degree and edge count also have second norm $O(n)$ by the edge expansion and the bound $\min(cR_t,n)$ on the degree mean up to constants, the replacement costs $O(\sqrt n)$ or less in second norm. Thus no infinite-volume constant need be supplied.

\begin{prop}\label{prop:degree}
For each coordinate \eqref{eq:deg} equals $Q_W$ plus a deterministic shift and an error with second moment $O(n)$. Theorem~\ref{th:emp} holds for these measurements.
\end{prop}
\begin{proof}
At a prescribed point, the actual mean degree differs from $F_b$ by $O(1)$, since only the older strip differs and its total mean is bounded. Each count is Poisson under insertion and changes by at most one under a second insertion. Hence
\[
 \E\max_b|D_b-F_b|^2\lesssim 1+\min(n,R_t),\qquad
 |G_g(\hat x,\hat r)-G_g(x,r)|\lesssim 1+\max_b|D_b-F_b|
\]
by \eqref{eq:inverse} and the true competitor. Put $F=F_1(x,r)$, $G=G_g(x,r)$ and $H=G-a_0F$. The full-line terms of $H$ cancel by definition. The two missing tails give, for every fixed $C_0$,
\[
 |H|\lesssim R_t\sum_{d=x,n-x}(1+d/R_t)^{1-q},\qquad
 \int_{R_t\le C_0N_0}H^2\dd\Lambda\lesssim N_0^{3-1/\gamma_t}=O(n),
\]
since integrating the squared tails in position costs $O(R_t^3)$.

By the edge expansion in Section~\ref{sec:count}, $E_W-\E E_W-\int F\dd\hp$ has second moment $O(n)$, using the bounded older correction. Subtract $Q_W$ from \eqref{eq:deg} and use the second moment estimate for $U_W-Q_W$ in Theorem~\ref{th:move}. Up to a deterministic shift and $O(\sqrt n)$ in second norm the result is
\[
 \sum_{D<N_0}H+\sum_{D\ge N_0}\big\{G-G_g(\hat x,\hat r)+a_0(D-F)\big\}.
\]
As $F\asymp\min(n,R_t)$, choose fixed $c_0,C_0>0$ so points below $R_t=c_0N_0$ have mean degree below $N_0/2$ and points above $C_0N_0$ have mean above $2N_0$ for large $n$. The chance of any wrong selection outside this band is $O(ne^{-cN_0})$ by insertion and Poisson tails. Force correct selection outside it for the estimate, at negligible second norm cost by polynomial fourth moments. Center the low sum by its deterministic mean and use the displayed integral bound. The band and higher region have bounded intensity $O(nN_0^{-1/\gamma_t})=O(1)$. For absolute sums there, expand the square by one- and two-point insertion and use $2|XY|\le X^2+Y^2$. This bounds the unselected band terms by the same $H^2$ integral times a constant, and the selected terms by the degree error bounds under up to two insertions, each $O(n)$ in second moment. This gives the result without independence of degrees or of selections. The empirical error transfer in Theorem~\ref{th:emp} applies.
\end{proof}

\subsection{Why the edge slope alone fails at the full endpoint}
At $t=0$ keep just $B-a_0 E_W$. The uncanceled first kernel is $H=G-a_0F$ above. Write $X=\int H\dd\hp$ and $\sigma_n^2=\E X^2$. The calculation in \eqref{eq:raw} with $f$ replaced by $f-a_0 A_\beta$ gives $\sigma_n^2\sim c_H n^{3/2}$ with $c_H>0$. Indeed $a_0$ is the $A_\beta$-weighted mean of $f/A_\beta$ on the line, strictly larger than the plateau value by the diagonal monotonicity. The integrand of the limiting variance is therefore positive on fully saturated windows. Here $A_\beta$ denotes the original profile cap in \eqref{eq:profile}.

This variance comparison also holds empirically at $m=n$. Since $|H|\lesssim n$, the Poisson exponent gives
\[
 \E X^4=3\sigma_n^4+\int H^4\dd\Lambda
 \le 3\sigma_n^4+C n^2\sigma_n^2 .
\]
The variance of the average of $X_j^2/\sigma_n^2$ on $n$ independent windows is $O(n^{-1/2})$, and the normalized squared empirical mean has expectation $1/n$. The remaining centered terms of the count and edge correction have second moment $O(n\log n)$ by Theorem~\ref{th:move} and the edge expansion. Cauchy--Schwarz now gives empirical variance asymptotic in probability to $c_H n^{3/2}$, even at a cancellation. In particular dividing by $n\log n$ gives divergence for this fixed slope with empirical centering.

\section{Extremes over a growing number of windows}\label{app:extreme}
Here the finite parameter list and two entries $i,j$ are fixed in advance. Indices of windows in the proof are local summation indices. For integer $m$, let $\widehat{\CC}_m$ be the left side of \eqref{eq:emp} on the first $m$ windows and set $\tau_m=\log m/\log n$, $h(s)=(1+s)/2$. For fixed $0<a<b<1$ define
\[
 D_m=(\widehat{\CC}_m-\CC_{h(\tau_m)})(i,j),\qquad
 L_\pm=\int_{h(a)}^{h(b)}\int(\pm k_i k_j)_+\dd M\dd\theta
\]
where the scale argument of $k$ is $\theta$.

\begin{theorem}\label{th:extreme}
For the oracle, marked calibration or degree measurements above, with maxima over $n^a\le m\le n^b$,
\[
 \PP\{\max_m(D_m)_+\le x,\ \max_m(-D_m)_+\le y\}
 \ \longrightarrow\ \exp(-L_+/x-L_-/y),\qquad x,y>0.
\]
A zero intensity gives a zero limiting coordinate. Both intensities are positive for distinct fixed offsets at a common critical threshold sufficiently close to and strictly above $\beta_*$ of Theorem~\ref{th:sign}. The deterministic reference may also be replaced by the polarized estimator \eqref{eq:win} from the first $n$ windows evaluated at $\tau_m$.
\end{theorem}
\begin{proof}
Write $P_j=Q_j+c_{\rm cal}+e_j$ for the measured vector on window $j$ with a common shift and $\E|e_j|^2=O(n)$. Given any separate calibration the window pairs are iid. For nonnegative conditionally iid $V_j$ the averages form a reverse martingale for the decreasing fields of the calibration, partial sum and future values, by exchangeability. Hence
$\PP(\max_{m\le N}m^{-1}\sum_{j\le m} V_j>y)\le \E V_1/y$.
Apply this to squared errors and squared pair vectors divided by $n\log n$, giving $\op(1)$ and $\Op(1)$ respectively for the maxima of the averages. Centering contracts on each prefix and Cauchy--Schwarz transfers all covariances simultaneously, including those using a shared calibration. The squared norm of the average of $Q_j/\sqrt{n\log n}$ is a reverse submartingale, with expectation $O(1/m)$, so centering is negligible uniformly for $m\ge n^a$. We use the rare-event limit below only for $Q$, after this uniform transfer of the prefix covariances.

\paragraph{One large pair.}
For $1\le T_0\le n$ a scalar contrast of the ordered integral restricted to $R\le T_0$ satisfies
\begin{equation}\label{eq:fourth}
 \E |Q^{\le T_0}|^4\lesssim (n\log n)^2+nT_0^2+nT_0^{3/2}+n^{3/2}T_0 .
\end{equation}
Use the moment expansion of Section~\ref{sec:pairs}, symmetrizing with half the kernel on each orientation. Two distinct vertices cost at most $Cn\int_1^{T_0}R\dd R$ by \eqref{eq:movenv}. Four give cycles or two doubled edges, bounded by the squared variance by Cauchy--Schwarz. Three give integrals of squared rows of the squared kernel, by $2|xy|\le x^2+y^2$ on a triangle with one edge doubled. For each setting, with younger point fixed, the squared row integral is bounded by $CR^2\int_R^\infty r^{d_t-5/2}\dd r\lesssim R^{3/2}$ by \eqref{eq:lensenv} in actual radii. With older point fixed the bound is $CT_0^{1/2}\min(n,r^{d_t})$ by integrating $R^2R^{-5/2}$ up to $T_0$. Squaring these two rows and integrating yields the last two terms, since $\int_1^\infty\min(n,r^{d_t})^2 r^{-5/2}\dd r=O(n^{1/2})$ by splitting at $n^{1/d_t}$. This proves \eqref{eq:fourth}.

For $l=n^{\theta+o(1)}$, $1/2<\theta<1$, the vector in one window satisfies, on continuity sets away from zero,
\begin{equation}\label{eq:rare}
 \frac{l^2}{n}\PP(Q/l\in\cdot)\longrightarrow
 \int_0^\infty\int\ind\{r k(\theta,w,z_0)\in\cdot\}r^{-3}\dd r\dd M .
\end{equation}
Indeed for $R\le\epsilon l$, \eqref{eq:fourth} gives scaled probability of an error above $\eta l$ at most $C_\eta\epsilon^2+o(1)$, since $n\log^2 n/l^2,l^{-1/2},\sqrt n/l$ vanish. For $R>A l$ use the first absolute bound of Section~\ref{sec:move} to get $C_\eta/A+o(1)$. Within the band discard shapes of envelope integral $\tau$ at cost $C_\eta\tau/\epsilon$. On a retained bounded box the expected number of raw pairs is $O(n/l^2)$. Given either endpoint, the mass of possible partners is at most $Cl\,l^{-3/2}$. Thus the expected number of two distinct pairs is $O((n/l^2)^2+(n/l^2)l^{-1/2})=o(n/l^2)$, including shared points. Compensating terms have deterministic means $O(n/l)=o(l)$. Each centered single integral has variance $O(nl^{-1/2})$ since its kernel is $O(l^{1/2})$ on intensity $O(nl^{-3/2})$. Chebyshev makes their tail probability $o(n/l^2)$. The remaining single raw jump has the pair intensity to this precision. Substitute $R=lr$ and use the kernel limit. Removing the truncations proves \eqref{eq:rare}, including tightness at infinity since the retained jumps are bounded after scaling and the excluded errors are arbitrarily small. The outer limiting mass at radius $x$ is $\int|k|^2\dd M/(2x^2)$. The estimates for radial tails and bounded continuous tests away from zero are uniform for $\log_n l$ in compact subintervals of $(1/2,1)$ by the sequential argument and dominated convergence.

\paragraph{Points on logarithmic time.}
Put $Y_j=Q_jQ_j^{\mathsf T}/(n\log n)$, $V_j=\operatorname{tr}Y_j$. On $[a/2,b]$ the points $(\tau_j,Y_j/j)$ converge away from zero matrix marks to a Poisson process with intensity
\begin{equation}\label{eq:rarepp}
 ds\int_0^\infty\int
 \ind\{r^2 k(h(s))k(h(s))^{\mathsf T}\in dY\}r^{-3}\dd r\dd M .
\end{equation}
Indeed take $l=\sqrt{jn\log n}$ in \eqref{eq:rare}. The weights $1/(j\log n)$ give Riemann sums in $s$ and the maximum individual probability tends to zero. For nonnegative continuous tests supported away from zero, multiply the independent Laplace factors. The sum of the first-order deficits tends to the integral of one minus the exponential of the negative test against \eqref{eq:rarepp}, and the sum of squared deficits vanishes. Positive trace cutoffs have no radial atoms, and the outer tail bound controls large marks. Above any positive trace cutoff there are finitely many limiting points at distinct times, avoiding the endpoints almost surely.

\paragraph{Small contributions to all prefixes.}
Start at $j_0=\lceil n^{a/2}\rceil$. Earlier terms cost $\op(1)$ uniformly for $m\ge n^a$ by $\E V_j=O(1)$. For $0<\epsilon<1$ put $Y_j^\circ=Y_j\ind\{V_j\le\epsilon j\}$. Then
\[
 \E Y_j^\circ=\CC_{h(\tau_j)}+o(1)
\]
uniformly from $j_0$ to $\lfloor n^b\rfloor$. Along $\tau_j\to s$ bound the scalar cap $\epsilon j$ between $n^{s-\eta}\log n$ and $n^{s+\eta}\log n$ for small $\eta>0$. For unit contrasts the expectation of the capped energy differs from the trace restriction by at most $\epsilon j\PP(V_j>\epsilon j)=O(1/\log n)$ by \eqref{eq:rare}. Use the expectation calculation of \eqref{eq:win}, send $\eta\downarrow0$ and polarize. Averaging these means up to $m$ gives $\CC_{h(\tau_m)}+o(1)$ uniformly since $j<m/\log n$ has negligible weight and the remaining logarithmic times differ by $o(1)$.

For $n^{a/4}\le x\le n^b$, \eqref{eq:rare} gives $\PP(V_j>x)\lesssim1/(x\log n)$. Splitting the second moment there and using the bounded first moment below gives
$\E\|Y_j^\circ\|_{\rm F}^2\lesssim n^{a/4}+\epsilon j/\log n$
in Frobenius norm. On $M\le m<2M$ the maximal partial-sum inequality for independent centered entries bounds the probability of average discrepancy above $\eta$ by $C_\eta(n^{a/4}/M+\epsilon/\log n)$, using sums from $j_0$ to $\min(2M,\lfloor n^b\rfloor)$. Summing over dyadic ranges starting at $n^a$ costs $o(1)+C_\eta\epsilon$.

\paragraph{From individual marks to maxima.}
A remaining point $Y_j/j$ contributes $(j/m)Y_j/j$ at a later prefix $m$. For fixed $\epsilon$, with arbitrarily high probability the number and sizes of the remaining points are bounded and their log times have a fixed positive separation from each other and from $a,b$, by \eqref{eq:rarepp}. At every prefix all but the most recent point have vanishing multipliers, and points before $a$ have vanishing effect. Each point inside $(a,b)$ attains multiplier one at arrival. The two signed extrema thus reduce to the extrema of the individual marks, up to an error vanishing as $n\to\infty$ and then $\epsilon\downarrow0$. Integrating $r^{-3}dr$ over $r^2(\pm k_i k_j)>x$ gives $(\pm k_i k_j)_+/(2x)$. The change $ds=2\dd\theta$ cancels the two. The positive and negative mark regions are disjoint, giving the product law.

At the indicated thresholds $H(0)<0$ and $H$ increases strictly up to the crossing of $f$, then stays positive and decreases to zero. Thus $J(1,z)=-2H(|z|/2)$ has one positive sign-change radius. For distinct offsets the dilations yield opposite signs between their shifted radii and equal positive signs near zero. Both extend to positive shape measure by continuity at every positive scale. This proves the intensity assertion. Uniform convergence in \eqref{eq:win} permits replacing the reference on the same sample.
\end{proof}

\section*{AI disclosure}
This contribution contains a mix of human-written and AI-generated text. Mark Gladden directed the research at EQP AI, selected the problems, substantially developed performant research and validation methods, and oversaw the work. Astra 6.3 and generative AI assisted with mathematical derivations, literature analysis, critique, and manuscript preparation. The results are presented with written proofs. No human proof verification or formalization is claimed.


\clearpage
\begin{thebibliography}{99}
\setlength{\itemsep}{6pt}

\bibitem{CS} A.~Chakrabarty and G.~Samorodnitsky.
Understanding heavy tails in a bounded world or, is a truncated heavy tail heavy or not?
\arxiv{1001.3218}.

\bibitem{HST} Trinh Khanh Duy, Y.~Hiraoka and T.~Shirai.
Limit theorems for persistence diagrams. \arxiv{1612.08371}.

\bibitem{G} Mark Gladden - Astra 6.3.
Cancellation in the first Betti number of age-dependent random graphs and stable limits for Poisson overlaps.
\href{https://hexagonmath.org/2612.09430v1}{Hexagon 2612.09430v1} (2026).

\bibitem{HJ} C.~Hirsch and P.~Juh\'asz.
On the topology of higher-order age-dependent random connection models.
\arxiv{2309.11407v1}.

\bibitem{HO} C.~Hirsch and T.~Owada.
Limit theorems under heavy-tailed scenario in the age dependent random connection models.
\arxiv{2409.05226}.

\bibitem{K} Z.~Kabluchko.
Functional limit theorems for sums of independent geometric L\'evy processes.
\emph{Bernoulli} \textbf{17} (2011), 942--968. \arxiv{0911.4139}.

\bibitem{KRT} Z.~Kabluchko, D.~Rosen and C.~Th\"ale.
Fluctuations of $\lambda$-geodesic Poisson hyperplanes in hyperbolic space.
\arxiv{2205.12820}.

\bibitem{KH} J.~Krebs and C.~Hirsch.
Functional central limit theorems for persistent Betti numbers on cylindrical networks.
\arxiv{2003.13490}.

\bibitem{LP} G.~Last and M.~D. Penrose.
Martingale representation for Poisson processes with applications to minimal variance hedging.
\arxiv{1001.3972}.

\bibitem{Myl} M.~Myllym\"aki, T.~Mrkvi\v cka, P.~Grabarnik, H.~Seijo and U.~Hahn.
Global envelope tests for spatial processes. \arxiv{1307.0239}.

\bibitem{RS} M.~Reitzner and M.~Schulte.
Central limit theorems for U-statistics of Poisson point processes.
\emph{Ann. Probab.} \textbf{41} (2013), 3879--3909. \arxiv{1104.1039}.

\end{thebibliography}
\end{document}